\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{url}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{cite}
\usepackage{tikz}
\usepackage{placeins}
\usepackage[hidelinks,pdfauthor={Qiyuan (Alex) Gu},
  pdftitle={A counterexample to the Scholz conjecture on addition chains}]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{enumitem}
\usepackage{thm-restate}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\theoremstyle{plain}

\Crefname{theorem}{Theorem}{Theorems}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{corollary}{Corollary}{Corollaries}
\Crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{definition}{Definition}{Definitions}
\Crefname{example}{Example}{Examples}
\Crefname{section}{Section}{Sections}

\newcommand{\gF}{\mathsf F}
\newcommand{\gB}{\mathsf B}
\newcommand{\gG}{\mathsf G}
\newcommand{\lev}{\operatorname{lev}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\cB}{\mathcal B}
\newcommand{\cX}{\mathcal X}
\newcommand{\cW}{\mathcal W}
\newcommand{\Q}{\mathbb Q}
\newcommand{\one}{\mathbf 1}
\newcommand{\prhigh}{\operatorname{pr}_{\mathrm{high}}}

\newcommand{\Vone}{\mathcal V_1}
\newcommand{\Vtwo}{\mathcal V_2}

\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb Z}
\newcommand{\sk}{N_{\mathrm{red}}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Fq}{\mathbb F_q}
\numberwithin{equation}{section}
\title{A counterexample to the Scholz conjecture on addition chains}
\author{Qiyuan (Alex) Gu\thanks{University of Chicago, Chicago, IL, USA.
Email \texttt{phoenix1203@uchicago.edu}.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let $\ell(n)$ be the minimum length of an addition chain for $n$.
In 1937 Scholz conjectured that $\ell(2^n-1)\le n-1+\ell(n)$ for every
positive integer $n$. We disprove the conjecture. We construct $n$ by
placing a one in its binary expansion for each incidence between copies
of points and lines of a finite projective plane. A short chain for $n$
uses the same sum at all the lines through a point. We show that a chain
of the conjectured length for $2^n-1$ would impose an order on the
incidences at each line. On three lines forming a triangle, these orders would force a coordinate of a monotone lattice path to return to
its former value after a strict increase.
\end{abstract}

\section{Introduction}

How many multiplications does it take to compute $x^n$ from $x$?
Recording the exponents gives an \emph{addition chain}
\[
  1=a_0<a_1<\cdots<a_r=n,\qquad
  a_j=a_s+a_t\quad(0\le s,t<j).
\]
The same earlier term may be used twice. Since both summands are smaller
than their sum, one can always discard unused values, identify repetitions
and sort the exponents in increasing order. Thus the minimum number of
multiplications is the minimum length $r$ of such a chain, denoted by
$\ell(n)$. See Knuth~\cite[Section~4.6.3]{Knu97}. Brauer~\cite{Bra39}
showed that $\ell(n)\sim\log_2 n$; for sharper estimates see
Erd\H{o}s~\cite{Erd60} and Sch\"onhage~\cite{Sch75}.

Write $M(n)=2^n-1$. A chain for $n$ suggests a way of computing $M(n)$.
Indeed, an addition $u+v$ gives the identity
\begin{equation}\label{eq:star}
 M(u+v)=2^vM(u)+M(v).
\end{equation}
In a \emph{star chain} the summand $u$ is always the preceding entry.
The other summand $v$ is then the difference of consecutive entries,
so the total number of doublings in \eqref{eq:star} is $n-1$. Denoting the minimum length of a star chain by
$\ell^*(n)$, we obtain Brauer's bound
$\ell(M(n))\le n-1+\ell^*(n)$~\cite{Bra39}. Two years earlier Scholz had
asked whether one could use the ordinary addition chain length.

\begin{conjecture}[Scholz~\cite{Sch37}]\label{conj:scholz}
For every positive integer $n$,
\[
 \ell(2^n-1)\le n-1+\ell(n).
\]
\end{conjecture}

Utz~\cite{Utz53} proved \Cref{conj:scholz} when the binary expansion of
$n$ has at most two ones, and Gioia, Subbarao and
Sugunamma~\cite{GSS62} when it has three; see also
Whyburn~\cite{Why65} and Gioia and Subbarao~\cite{GS79}.
Stolarsky~\cite{Sto69} proved lower bounds for $\ell(2^n-1)$.
Hansen~\cite{Han59} showed that $\ell(n)$ can be strictly smaller than
$\ell^*(n)$. He extended Brauer's argument to a larger family, the
$\ell^0$-chains, whose minimum length satisfies
$\ell(n)\le\ell^0(n)\le\ell^*(n)$, and proved that
$\ell(M(n))\le n-1+\ell^0(n)$. Clift~\cite{Cli11} found that
$\ell^0(n)=\ell(n)$ for $n<5784689$ and that equality holds in
\Cref{conj:scholz} for $n\le64$. Aiello and Subbarao~\cite{AS93} conjectured that $2^n-1$
has an addition chain of length exactly $n-1+\ell(n)$ for every $n$,
which implies \Cref{conj:scholz}, and verified this for $n\le128$.
See Guy~\cite[Section~C6]{Guy04} for further references.

The difficulty in using \eqref{eq:star} for a general chain is already
visible when one sum is used in several others. For example, once $u$
has been computed, $u+v$ and $u+w$ cost one addition each. Starting from
$M(u)$ one can share the first $\min(v,w)$ doublings, but the two
additions then occur at prescribed positions among the doublings.
We use many such choices simultaneously. The sums are indexed by points
of a projective plane and the places where they are used by lines.

Let $q$ be a prime, $v=q^2+q+1$ and $m=vq^2$. Take $q^2$ copies of
each point and line of $\mathrm{PG}(2,q)$. Write $a\sim b$ when the
point of copy $a$ lies on the line of copy $b$. For a positive integer
$T$ put
\begin{equation}\label{eq:construction}
\begin{aligned}
 \alpha_a&=T^a,\qquad \beta_b=T^{m+b} &&(1\le a,b\le m),\\
 c&=T^{2m+1},\qquad K=2m+q^3-1,\\
 n&=2^c+\sum_{a\sim b}2^{\alpha_a+\beta_b}.
\end{aligned}
\end{equation}

\begin{restatable}{theorem}{mainThm}\label{thm:main}
For the choices of $q$ and $T$ in \Cref{sec:plane}, the integer $n$
in \eqref{eq:construction} satisfies
\[
  \ell(n)\le c+K,\qquad \ell(2^n-1)>n-1+c+K.
\]
In particular, $\ell(2^n-1)>n-1+\ell(n)$.
\end{restatable}

It follows also that $\ell^0(n)>c+K$. The difference between the two
bounds in the theorem comes from the incidence relation. There are more
than $q^7$ incidences in \eqref{eq:construction}, yet fewer than $3q^4$
additions besides the $c$ doublings suffice for $n$. We first prove an
upper bound on the number of incidences that can be ordered subject to
an additive constraint at their two ends. The constraint has a simple
geometric consequence. Among the six incidences of a triangle with its
sides, an alternating sum vanishes, whereas the order on one of the
sides forces it to be nonzero.

To see why orders occur, consider a chain ending at $M(n)$ as a directed
graph, with an arc for each summand. Its number of paths is $2^n-1$.
In a short chain, deleting and then restoring arcs in order of the
distance between their ends gives long products of the form
\[
 \prod_{j=0}^{L-1}(1+2^{-2^j A})
       =\frac{1-2^{-2^L A}}{1-2^{-A}} .
\]
The numerator and denominator allow us to vary the end widths of these
products independently. The resulting identities have positive
coefficients. One identity recovers the point--line incidences from the
widths. Another gives paths in an integer lattice, one coordinate for
each row of the incidence matrix. Traversing such a path orders the
rows of a column. The crucial issue is how much of the position of a
step on this path is determined separately by its two ends in the
original chain. The public repository \url{https://github.com/FireflySentinel/wp-open-math-problem-llm-experiment/tree/main/scholz-conjecture} contains a Lean formalization of the proof and the latest version of this manuscript.

\section{Point and line sums}\label{sec:plane}

We use logarithms to base two. Set $C=2^{10^6}$ and take $q$ to be
the least prime divisor of $(2^{C^2})!+1$. Thus $q>2^{C^2}$. Put
\[
 D_0=2^{2^{q^{10}}},\qquad E(x)=2^{x^{20}},\qquad
 D_{j+1}=E^{\circ20}(D_j),\qquad T=D_{D_0+20},
\]
where the superscript $\circ$ denotes iteration. The gaps between
successive $D_j$ will separate products of different lengths. In the
incidence estimates we write $\lambda=\log q$ and $Z=2^{1000}$.
We will use
\begin{equation}\label{eq:size}
 Z^{100}<\lambda/10^6,\qquad
 Z^{100}(1+\lambda)^{100}<q^{1/1000}.
\end{equation}

Take the one- and two-dimensional subspaces of $\Fq^3$ as points and
lines, respectively, with inclusion as incidence. Counting vectors
and linear forms up to scalar gives $v$ points and $v$ lines. Each
line has $q+1$ points and each point lies on $q+1$ lines, by the same
count in dimension two. Two distinct lines meet in one point, and two
distinct points determine one line. Represent a point by a vector and
a line by a normal vector, normalizing the first nonzero coordinate
to $1$. On each side order the copies lexicographically by this vector
with entries in $\{0,\ldots,q-1\}$ and then by the copy number in
$\{1,\ldots,q^2\}$. The exponents $\alpha_a+\beta_b$ are distinct
by their base-$T$ expansions, and all are below $c$. Hence
$2^c<n<2^{c+1}$.

\begin{proposition}\label{prop:upper}
The integer $n$ in \eqref{eq:construction} has an addition chain with
at most $c+K$ steps.
\end{proposition}
\begin{proof}
For a point $P$ and a line $L$ form
\[
  \sigma_P=\sum_{a:\,P(a)=P}2^{\alpha_a},
       \qquad \tau_L=\sum_{P\in L}\sigma_P.
\]
Here $P(a)$ denotes the point of copy $a$, and we write $L(b)$ similarly.
Starting with $1$, double $c-\beta_m$ times. Since
$\alpha_m<c-\beta_m$, all the powers needed for the $\sigma_P$ have
occurred. The two families of sums cost $v(q^2-1)$ and $vq$ additions.
Now evaluate
\[
 n=2^c+\sum_{b=1}^m2^{\beta_b}\tau_{L(b)}
\]
by Horner's rule. Add $\tau_{L(m)}$ to $2^{c-\beta_m}$, double
$\beta_m-\beta_{m-1}$ times, add $\tau_{L(m-1)}$, and continue down
to $\tau_{L(1)}$. The last $\beta_1$ doublings give $n$. The number
of doublings is $c$, and the number of other additions is
$v(q^2-1)+vq+m=2m+q^3-1$.
\end{proof}

\subsection{Ordering the incidences on a line}\label{sec:order}

The following proposition will be used at the end of the proof.
Consider a disjoint union of projective planes of order $q$, allowing
the dual plane as well. In each plane take at most $q^2$ copies of
each point and of each line. Index the point copies, called \emph{rows},
by distinct positive integers $p$, and the line copies, called
\emph{columns}, by distinct indices $i$. The indices are distinct
across the planes as well. Write $P(p)$ and $L(i)$ for the underlying
point and line in this notation.

In each column $i$ list some distinct incident rows in an arbitrary
order. Give every entry $(p,i)$ two labels $a$ and $\gamma$, where $a$
determines $p$ and $\gamma$ determines $i$. A row or column may have
several labels. For each row index $s$ let
\begin{equation}\label{eq:add}
 F_s(p,i)=R_s(a)+C_s(\gamma)
\end{equation}
on the listed entries, with values in a vector space. In particular
$F_s$ has zero alternating sum around every cycle of the bipartite
graph on the labels.

\begin{proposition}\label{prop:order}
Suppose that the total number of labels is at most $q^{4.01}$ and
the following conditions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item\label{it:zero}
For each entry $(p,i)$ we have $F_s(p,i)=0$ for all but at most
$100\lambda$ rows $s$ in its plane with $P(s)\notin L(i)$.
\item\label{it:sep}
If $s$ occurs strictly between $p$ and $p'$ in the list of column $i$
and $s<\max(p,p')$, then $F_s(p,i)\ne F_s(p',i)$.
\end{enumerate}
Then the total number of listed entries is less than $q^{6.7}$.
\end{proposition}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\begin{scope}[shift={(0,0)}]
\coordinate (A) at (0,0); \coordinate (B) at (4.8,0);
\coordinate (C) at (1.9,2.45);
\draw[thick] (A)--(C)--(B);
\draw[very thick] (A)--(B);
\foreach \p in {A,B,C} \fill (\p) circle (2pt);
\fill (2.65,0) circle (2pt);
\node[below] at (A) {$P(p)$};
\node[below] at (B) {$P(p')$};
\node[below] at (2.65,0) {$P(s)$};
\node[above] at (C) {$P(t)$};
\node[above left] at (.95,1.2) {$L(k)$};
\node[above right] at (3.4,1.2) {$L(j)$};
\node[above] at (2.25,.04) {$L(i)$};
\end{scope}
\begin{scope}[shift={(9.25,1.23)}]
\foreach \ang/\nam/\lab in {210/a/a,270/i/\gamma_i,330/b/a',30/j/\gamma_j,90/t/a'',150/k/\gamma_k}
  {\coordinate (\nam) at (\ang:1.48cm);
   \node at (\ang:1.88cm) {$\lab$};}
\draw[thick] (b)--(j)--(t)--(k)--(a);
\draw[very thick] (a)--(i)--(b);
\foreach \p in {a,b,t,i,j,k} \fill (\p) circle(2pt);
\path (a)--node[above right] {$+$} (i)--node[above left] {$-$} (b)
 --node[left] {$+$} (j)--node[below left] {$-$} (t)
 --node[below right] {$+$} (k)--node[right] {$-$} (a);
\end{scope}
\end{tikzpicture}
\caption{Three lines and the corresponding cycle of labels. If the four
values of $F_s$ on the two other lines vanish, the two values on $L(i)$
coincide. The order in the list of $i$ separates them.}
\label{fig:triangle}
\end{figure}

\begin{proof}
Join the two labels of each listed entry by an edge. This graph is
simple since an entry occurs only once. Each row and column has at most
$(q+1)q^2\le2q^3$ entries. Discard rows and columns with more than
$q^{1/2}$ labels, losing at most $2q^{6.51}$ edges. Denote the number
of remaining edges by $e$. We keep the original lists throughout.

In each plane choose a uniformly random copy of every line. At each
point choose a uniformly random copy with probability $1/12$ and
choose none otherwise. All choices are independent, and we include
unused copies to make the number of choices $q^2$ at every point and
line. Retain the vertices belonging to selected copies and the edges
between them. The expected number of edges is $\mu=e/(12q^4)$.

For two entries in the same list, say $p>p'$, discard one of their
edges if both were retained and fewer than $3q^2$ rows smaller than
$p$ lie strictly between them. For fixed $p$ there are at most $3q^2$
such $p'$ in each direction. Conditional on retaining the edge of $p$,
the probability of retaining that of $p'$ is at most $1/(12q^2)$,
being zero if they represent the same point. Thus the expected number
of edges left is at least $\mu/2$.

We claim that the resulting graph has girth at least eight. Two distinct
column labels adjacent to a common row label represent distinct columns,
hence distinct lines by the sampling. The dual statement holds for
row labels. This excludes a quadrangle. In a hexagon the three lines
are distinct. Take its two entries $p>p'$ on one line $L(i)$. Among
the $3q^2$ intervening rows smaller than $p$, at most $2q^2$ belong to
the other two lines, since either line meets $L(i)$ in a single point.
By~\ref{it:zero}, at most $400\lambda$ others give a nonzero value
on any of the four edges on those lines. Choose a remaining row $s$.
The alternating sum in \eqref{eq:add} now gives
$F_s(p,i)=F_s(p',i)$, contrary to~\ref{it:sep}. See \Cref{fig:triangle}.

A simple bipartite graph of girth at least eight on $V$ vertices has
at most $2V^{4/3}$ edges. Indeed, if there are $E'>0$ edges, successively
deleting vertices of degree less than $E'/V$ leaves a nonempty graph
of minimum degree $d\ge E'/V$. The paths of length at most three
from a fixed vertex without immediate reversals have distinct ends.
Consequently $V\ge1+d+d(d-1)+d(d-1)^2$.

Finally $V$ is a sum of independent contributions from the individual
points and lines, each at most $q^{1/2}$. Thus
\[
 \mathbb E V\le q^{2.01},\qquad
 \mathbb E V^2\le(\mathbb E V)^2+q^{1/2}\mathbb E V\le2q^{4.02}.
\]
It follows that $e/(24q^4)\le2(\mathbb E V^2)^{2/3}\le4q^{2.68}$.
Adding the discarded edges gives at most $96q^{6.68}+2q^{6.51}<q^{6.7}$.
\end{proof}

\FloatBarrier
\section{Two lemmas on binary carries}\label{sec:carries}

The binary expansion of $M(n)$ has no zero. We need two consequences
for a sum of positive integers equal to $M(n)$. The first identifies
the effect of adding one more binary choice to a path. The second bounds how often the choice between including and omitting a
factor can change along a geometric progression.

\subsection{Rank one on the faces of a cube}

Index the vertices of a cube by the integers $0\le s<2^d$ written in
binary. The order of the $d$ digits in the following lemma can be any
linear order, independently of their significance in binary notation.

\begin{lemma}\label{lem:cube}
Let $X\ge 2^{100}$ be a power of two and let $b_0,\ldots,b_{2^d}$
be positive dyadic rationals with $b_0=1$, $b_s\le X^{1/100}$ and
denominators at most $X^{1/1000}$. Put $c_s=Xb_s-b_{s+1}$.
Suppose that for any two digits nonconsecutive in the given order,
fixing the other digits gives a $2\times2$ matrix of $c_s$ of
determinant zero. Then
\[
 b_{2^{j+1}}=b_{2^j}^2
\]
for all but at most three digits $j\in\{0,\ldots,d-1\}$.
\end{lemma}
\begin{proof}
On such a face the two diagonal products of $Xb_s-b_{s+1}$ are equal
as polynomials in $X$. Indeed, multiplying the difference by the square
of the largest denominator clears all denominators, and each coefficient
has absolute value less than $X^{1/10}$. Successive reduction modulo
$X$ and division by $X$ give the assertion. The leading coefficients
agree and are positive. Comparing the roots shows that the unordered
pairs of ratios $r_s=b_{s+1}/b_s$ on the two diagonals coincide.

In particular $\log r_s$ has zero mixed difference in the two digits.
The difference on changing a single digit therefore depends only on
its immediate neighbours. If two digits at distance at least three
could both affect the ratio, we could prescribe their disjoint sets
of neighbours to make both differences nonzero. On the resulting
face neither entry adjacent to a given corner would equal its value,
contrary to equality of the diagonal pairs. Thus at most three
consecutive digits affect $r_s$. For any other digit $j$,
\[
 b_{2^j}=\prod_{s=0}^{2^j-1}r_s
       =\prod_{s=2^j}^{2^{j+1}-1}r_s=b_{2^{j+1}}/b_{2^j}.
 \qedhere
\]
\end{proof}

\subsection{Products with missing factors}

\begin{lemma}\label{lem:alternations}
Let $w_1,\ldots,w_t$ be positive integers with $w_{j+1}\ge2w_j$.
Suppose that
\begin{equation}\label{eq:sumprod}
 2^n-1=\sum_{\pi=1}^{h}2^{a_\pi}
                    \prod_{j\in I_\pi}(1+2^{w_j}),
 \qquad a_\pi\in\Z_{\ge0},\quad I_\pi\subseteq\{1,\ldots,t\}.
\end{equation}
On any interval of indices where the widths double exactly, the sequence
$\ind_{j\in I_\pi}$ changes value fewer than $(10P_0)^{2h+10}$ times
for each $\pi$, where $P_0=1000(h+1)$.
\end{lemma}
\begin{proof}
Suppose that a summand violates the bound and distinguish this summand.
We first find a subinterval, divided into a lower and an upper part,
with the following properties. The distinguished summand includes at
least $P_0$ of the upper indices. Every summand missing any index of
the subinterval misses at least $P_0$ lower indices, and the
distinguished summand is one of these.

Discard the first $P_0$ indices and divide what remains as evenly as
possible by the number of changes in the distinguished sequence.
If some summand misses an index but misses fewer than $P_0$ lower
indices, remove its missing indices from the lower part and retain
the longest piece as measured by changes in the distinguished sequence.
With $u\ge10P_0$ changes before division, each part has at least
$(u-2)/2$ changes. Removing the indices destroys at most $2P_0$
changes and leaves at most $P_0$ pieces, so we retain at least
$u/(10P_0)$ changes. Divide again. Each repetition adds a summand
containing the whole current interval. In at most $h$ repetitions we
obtain the required division, with more than $2P_0$ changes still in
each part.

Write $P$ for the first width, $P'$ for the first upper width and
$P''$ for twice the last width. For a summand containing the whole
interval its factors there give
\[
  1+2^P+2^{2P}+\cdots+2^{P''-P}.
\]
The sum of the smaller widths is less than $P$. Fixing the choices
of larger widths therefore gives a string of $P''$ binary positions
of period $P$, translated by $a_\pi$ and the chosen larger widths.
Different strings of one summand start at least $P''$ apart. Indeed,
in a difference of two subset sums the largest differing width
dominates all smaller ones by at least the first available width.
The same argument shows that no carries occur within a summand.

Vary just the upper choices in the distinguished summand. This gives
at least $2^{P_0}$ ones in an interval of length $P''$, separated by
at least $P'$. All lie in $[0,n)$. One of them has distance greater
than $P'/4$ from $0,n$ and from all ends of the periodic strings
above, since each summand has at most six such ends in the interval
enlarged by $P'/4$ on either side.

Around this one consider the complete blocks of $P$ binary digits
aligned at multiples of $P$ within distance $P'/4$. The summands
containing the whole interval contribute the same digit sum $\Sigma$
in base $2^P$ to each block. Each remaining summand meets at most
$4(P'/P)2^{-P_0}$ blocks. In fact there are at most two relevant
translations by widths at least $P'$, at most $(P'/P)2^{-P_0}$ lower
choices, and the widths below $P$ meet at most two blocks for each
choice. Since $P'/P\ge2^{P_0}$, on either side of our one there are
at least $P'/(4P)-2$ complete blocks and fewer than $P'/(100P)$
receive any of these extra digits. Thus two consecutive blocks on
each side receive none.

Put $D=2^P$. All carries are between $0$ and $h<D$. In two consecutive
blocks with no extra digits the incoming carries must be the same
$u$, since $\Sigma+u\equiv D-1\pmod D$ determines $u$. Hence
$\Sigma+u=D-1+Du$. In any intervening block with extra digit sum $e$
and incoming and outgoing carries $u_1,u_2$ we have
\[
 D(u_2-u)=u_1-u+e .
\]
Once $e>0$ the carry increases strictly above $u$ and can never
return to it. The chosen one gives just such a digit, a contradiction.
\end{proof}

\section{Path counts in a short addition chain}\label{sec:paths}

Suppose henceforth that there is a chain
\begin{equation}\label{eq:short}
  1=a_0<\cdots<a_N=Y=2^n-1,\qquad N\le n-1+c+K .
\end{equation}
Fix two summands for each step. Direct an arc from each summand, or
\emph{parent}, to the sum, keeping both parallel arcs for a doubling.
Induction on $j$ shows that $a_j$ counts the paths from $0$ to $j$.
Unless endpoints are specified, paths go from $0$ to $N$.
If $\nu(x)$ counts the ones in the binary expansion of $x$, then
\[
  \nu(Y)=n>2^c,\qquad
  \nu(x+y)\le\nu(x)+\nu(y),\qquad \nu(2^j x)=\nu(x).
\]
We will use the first inequality to count choices of arcs and the
equality $Y=2^n-1$ to determine their spans.

\subsection{Choices at steps with unequal parents}

Denote the larger and smaller parents of step $j$ by $a_j^+$ and
$a_j^-$ and their arcs by the large and small arc, breaking ties
arbitrarily. Put
\[
 g_j=\log(a_j^+/a_j^-),\qquad
 \delta_j=1-\log(a_j/a_{j-1}).
\]
Since $a_j\le2a_{j-1}$ the $\delta_j$ are nonnegative, and
$\sum_j\delta_j=N-\log Y\le c+K$.
For an integer $z\ge10$ partition the steps into
\[
 \gF(z)=\{j:g_j\ge z\},\quad
 \gB(z)=\{j:g_j<z,\ \delta_j\ge1/4\},\quad
 \gG(z)=\{j:\delta_j<1/4\}.
\]
Indeed $g_j\ge z$ implies $\delta_j\ge1-\log(1+2^{-z})>1/4$.
Write $b(z),m_{\gB}(z),H(z)$ for the three cardinalities, suppressing
$z$ when fixed. Define the level $\lev(j)$ to be the number of
$\gG$ steps up to and including $j$. For $j\in\gF$ write $l_j$ for
the \emph{span} of its small arc, the difference in levels of its ends.

Every step of $\gG$ has both parents in the preceding level. In fact
its smaller parent exceeds $(2^{3/4}-1)a_{j-1}>2^{-3/4}a_{j-1}$,
whereas each intervening $\gG$ step increases the value by a factor
greater than $2^{3/4}$. Likewise the large parent of a step of $\gF$
is in its own level, since it exceeds $a_{j-1}/(1+2^{-z})$. Both
parents of a step of $\gB$ are at most $2(z+1)$ levels below it,
since each exceeds $a_{j-1}/(1+2^z)$. Every large arc crosses at most
one level, by $a_j^+>a_{j-1}/2$.

Record for a path the set $S\subseteq\gF$ of steps at which it uses
the small arc. Call $S$ feasible if it occurs, and let $A(S)$ count
the paths giving it.

\begin{lemma}\label{lem:choices}
With $d=6(z+1)m_{\gB}$ we have, for any family $\mathcal S$ of
feasible sets and any $I\subseteq\gF$,
\begin{align}
 \nu\left(\sum_{S\in\mathcal S}A(S)\right)&\le(1+d)|\mathcal S|,
     \label{eq:weight}\\
 2^{-H+d+\sum_{j\in I}(l_j+1)}A(S)&\in\Z\qquad(S\subseteq I).
     \label{eq:div}
\end{align}
\end{lemma}
\begin{proof}
Trace a path backwards with $S$ fixed. Set aside every level boundary
crossed by an arc of a $\gB$ step or having such a step in the lower
level. This accounts for at most $5(z+1)m_{\gB}$ boundaries. Of the
others, those crossed by the prescribed small arcs are determined.
Each remaining boundary must be crossed by its unique $\gG$ step.

At such a step descend from either parent. Within the lower level
all choices are prescribed. A continuation must reach the last
prescribed step of $S$ there, or, if there is none, the first vertex
of the level. Thus the admissible choices coalesce, even when a
prescribed small arc has span zero. They give a fixed factor of one
or two, always two if there is no prescribed step in the lower level.
After these powers of two are removed, only the $\gB$ steps and
the boundaries set aside give binary choices. Hence $A(S)$ is a
power of two times an integer at most $2^d$, proving \eqref{eq:weight}.
At least $H-d-\sum_{j\in S}(l_j+1)$ boundaries give a factor two,
which proves \eqref{eq:div}.
\end{proof}

\begin{lemma}\label{lem:count}
Let $D(z)=\sum_{g_j<z}\delta_j$ and
$J(z)=\sum_{g_j\ge z}\log(1+2^{-g_j})$. Then
\begin{align}
 c-\log(1+6(z+1)m_{\gB}(z))&\le b(z)\le c+K-D(z)+J(z),
                                      \label{eq:count}\\
 J(z)&\le2^8(K+z+20)2^{-z},\qquad
 m_{\gB}(z)\le2^6(K+z+20).             \label{eq:tail}
\end{align}
\end{lemma}
\begin{proof}
Apply \eqref{eq:weight} to all choices and sum
$\delta_j\ge1-\log(1+2^{-g_j})$ over $\gF(z)$ to get \eqref{eq:count}.
Now $m_{\gB}(z)\le4D(z)$, and
$\log(1+24(z+1)D(z))\le D(z)/2+z+10$. Consequently
$D(z)\le2(K+J(z)+z+10)$. For $r\ge z$ every step with
$r\le g_j<r+1$ is in $\gB(r+1)$. Summing by these intervals gives
\[
 J(z)\le2\sum_{r\ge z}2^{-r}m_{\gB}(r+1)
 \le32\cdot2^{-z}\bigl(K+J(z)+z+12\bigr).
\]
Solving and substituting back proves \eqref{eq:tail}.
\end{proof}

We now take $z=10$ unless otherwise indicated. The growth of $\log a_j$
along the $\gG$ steps is their number less a loss at most $D(10)$.
The other steps together contribute at most $m_{\gB}+J(10)$. Thus
$|\lev(j)-\log a_j|\le2^{12}K$ and
\begin{equation}\label{eq:height}
 |H-n|,\quad |b-c|,\quad |l_j-g_j|\ \ (j\in\gF)
       \ \le\ 2^{15}K .
\end{equation}
For the last estimate use $a_j/2\le a_j^+\le a_j$. Comparing
$b(10)$ with $b(\lceil x+2^{15}K+11\rceil)$ in \Cref{lem:count}
now gives
\begin{equation}\label{eq:shortspan}
 \#\{j\in\gF:l_j\le x\}\le 2^{17}K+2\log(x+2^{17}K)
       \qquad(x\ge0).
\end{equation}

\subsection{Ordering the arcs by span}\label{sec:span}

Delete the small arcs of $\gF$ and restore them in increasing order
of span, breaking ties by chain order. In this order index them by
$i=1,\ldots,b$, using $l_i,g_i$ for their original parameters. Levels
are unchanged. Let $Y_i$ count the paths after $i$ restorations and set
\[
 R_i=1-2^{-n}Y_i,\qquad S_i=2^{20}K+\sum_{j\le i}(l_j+1).
\]
The role of $S_i$ is to bound the denominator of $R_i$.

\begin{lemma}\label{lem:span}
We have $S_b\ge n$. For $0\le i<b$,
\begin{align}
 2^{-S_i}\le R_i
 &\le 2^{-l_{i+1}+2^{18}K}(l_{i+1}+2^{18}K)^2,\label{eq:R}\\
 l_{i+1}&\le S_i+2^{19}K+8\log(S_i+2).\label{eq:growth}
\end{align}
For all but at most $2^{140}K$ such indices,
\begin{equation}\label{eq:regular}
 S_i\ge2^{100}K,\qquad |l_{i+1}/S_i-1|\le2^{-100}.
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:div} and \eqref{eq:height}, $2^{S_i}R_i$ is a positive
integer. In particular $R_b=2^{-n}$ gives $S_b\ge n$. For a uniform
path through a step the probability of using the small arc is
$a_j^-/(a_j^++a_j^-)\le2^{-g_j}$. Thus for $t=l_{i+1}$,
\[
 R_i\le2^{-n}+\sum_{j>i}2^{-g_j}
 \le2^{-n}+2^{-t+2^{15}K}\sum_{a\ge0}2^{-a}
       \bigl(2^{17}K+2\log(t+a+1+2^{17}K)\bigr)
\]
by \eqref{eq:shortspan}. Since $t\le H$, this proves \eqref{eq:R}.
Taking logarithms gives first $t\le4S_i$ and then \eqref{eq:growth}.

To bound the deviations in both directions put
$x_i=\log(S_{i+1}/(2S_i))$. By \eqref{eq:shortspan},
$S_i\ge2^{i/4}$ for $i>2^{22}K$. Before this index $x_i\le2$,
and afterwards its positive part is at most
$(2^{19}K+8\log(S_i+2)+1)/S_i$, by $\log(1+y)\le2y$ for $y\ge0$.
Thus $\sum_i\max(x_i,0)\le2^{25}K$. On the other hand
\[
 \sum_i x_i=\log(S_b/S_0)-b\ge-2^{23}K
\]
by \eqref{eq:height} and $n>2^c$. Hence $\sum_i|x_i|<2^{27}K$.
Once $S_i\ge2^{100}K$, a violation of \eqref{eq:regular} gives
$|x_i|>2^{-103}$. Including the first $2^{22}K+500$ indices
gives the claimed bound.
\end{proof}

\section{Geometric sums in the path count}\label{sec:factors}

If a restoration multiplies the path count by $1+R_{i-1}$, then
$R_i=R_{i-1}^2$. We show that this happens almost everywhere, with
$R_{i-1}$ an inverse power of two. We also need to know where the
multiplication occurs in the chain.

\begin{proposition}\label{prop:factors}
Except for fewer than $2^{300}K$ indices $i$, the small arc restored
at $i$ belongs to a segment of the chain of width
$w_i\in\{l_i,l_i+1\}$ such that
\begin{equation}\label{eq:exact}
 R_{i-1}=2^{-w_i},\qquad R_i=2^{-2w_i}.
\end{equation}
The segments have disjoint interiors. A path either crosses the
segment from entrance to exit or skips it entirely. Between its ends
there are $2^{w_i}$ paths avoiding the small arc and one using it.
The levels of the two ends differ by $w_i$.
\end{proposition}

\subsection{Adjacent intervals in chain order}

We first describe the local possibilities for a small arc. Associate
to it the interval $[s,r]$ of levels of its ends. If a small parent
precedes the preceding $\gF$ step in chain order, the two small arcs
cannot occur together. More generally, count consecutive pairs of
$\gF$ steps for which one of the four binary choices is impossible.
Of $t$ such pairs at least $t/2$ can be chosen disjointly. By
\eqref{eq:weight},
\[
 2^c<n\le(1+66m_{\gB})\,2^b(3/4)^{t/2}.
\]
Thus $t\le2^{22}K$ by \eqref{eq:height} and \eqref{eq:tail}.

Set aside the later member of each such pair and every step of span
at most $20$. The remaining intervals have disjoint interiors.
Mark intervals within $30$ levels of a $\gB$ step, either end of a
small arc set aside, or the beginning or end of the chain. Each such
position marks at most six intervals. No $\gB$ arc reaches into an
unmarked interval, and no other $\gF$ arc has an end in its interior.
Call intervals sharing an endpoint neighbours.

In an unmarked interval let $U$ be the last value of level $s$ and
$A$ the first of level $r$. The small parent is $U$, since passing
over a preceding $\gF$ step in level $s$ was excluded. Of the $l=r-s$
steps of $\gG$ from level $s$ to $A$, all but possibly the first are
doublings. In level $r$ the new sum is $A'=A+U$. The next $\gG$
step gives
\[
                 2A+\eps U,\qquad \eps\in\{0,1,2\}.
\]
If $\eps=0$, using the small arc to $A'$ forces the next $\gF$ step
to use $A'$ as its small parent, or is impossible. Mark these intervals
too. The same choice count bounds their number, with at most one
extra interval at the end. Exclude also intervals at distance at most
four from a mark along a sequence of neighbours. By \eqref{eq:shortspan}
and the preceding counts, fewer than $2^{35}K$ intervals have been
excluded or set aside. Call the remaining intervals \emph{regular}. All arcs remain in the chain.

For a regular interval the relative factor for using its small arc,
when the interval is traversed, is
\[
                    x_i=2^{-l_i}\eps_i/2 .
\]
Indeed the arc bypasses $l_i$ binary choices and $\eps_i$ of the two
arcs of the next $\gG$ step lead to $A'$. If the next abutting small
arc is used and leads back directly to $A'$, we must multiply the
joint count by $2/\eps_i$. These factors, one at each common end,
account for all dependence between choices. To see this, descend
through each level from the upper end. If the small arc is avoided,
both choices lead back to $A$. If the arc is taken, the descent
continues at $U$, where exactly the same rule applies to a preceding
abutting interval. We call a pair \emph{interacting} when its joint
factor is two.

\begin{lemma}\label{lem:local}
Suppose interval $i$ is regular and \eqref{eq:regular} holds at $i-1$.
Put $Q_i=(Y_i-Y_{i-1})/Y_{i-1}$. Then $Q_i=x_i$ if no interacting
neighbour has been restored. Otherwise, if $a$ is the least span of a
restored interacting neighbour,
\begin{equation}\label{eq:interaction}
           2^{-a-4}\le Q_i/x_i-1\le2^{-a+5}.
\end{equation}
\end{lemma}
\begin{proof}
No earlier small arc can skip the interval. Indeed
$l_{i-1}\le4S_{i-2}\le0.8S_{i-1}$ when $i>1$, whereas
$l_i\ge(1-2^{-100})S_{i-1}$. To skip an abutting neighbour without
skipping this interval an outside arc would have to end or start at
the common boundary. Such an arc was excluded by the marking. Thus
we can apply the local count both to the interval and to its neighbours.

Among paths counted by $Y_{i-1}$ the odds for taking a restored
interacting neighbour of span $l$ are between $2^{-l-1}$ and
$4\cdot2^{-l}$, by switching its choice with all others fixed outside
the local intervals. Its probability is between $2^{-l-2}$ and
$4\cdot2^{-l}$. The ratio $Q_i/x_i$ is the mean of $2^t$, where $t$
counts the restored interacting neighbours used by the path.
There are at most two. The probability for the shortest one gives
the lower bound, and three times the sum of the probabilities gives
the upper bound.
\end{proof}

\subsection{Consecutive restorations}

\begin{lemma}\label{lem:square}
Suppose \eqref{eq:regular} holds at $i,\ldots,i+20$, and intervals
$i+1,\ldots,i+20$ are regular. For at least seventeen of the twenty
indices $j=0,\ldots,19$,
\begin{equation}\label{eq:square}
      Q_{i+j+1}=R_{i+j},\qquad R_{i+j+1}=R_{i+j}^2 .
\end{equation}
\end{lemma}
\begin{proof}
Let $\Lambda=S_i$ and $X=2^\Lambda$. Repeated application of
\eqref{eq:regular} gives
$|l_{i+1+j}-2^j\Lambda|\le2^{-65}\Lambda$ for $0\le j\le20$.
Among the paths counted by $Y_{i+20}$ code the twenty choices
as an integer $s$, digit $j$ corresponding to restoration $i+1+j$.
Write $c_sX^{-s-1}$ for the number with code $s$ divided by $2^n$.
All codes occur. Follow large arcs backwards except at the prescribed
intervals, choosing an arc leading to $A'$ when required. Large arcs
cross at most one level, the prescribed intervals have disjoint
interiors, and $\eps\ge1$ at each such end.

Set $b_0=1$ and $b_{s+1}=Xb_s-c_s$. Equivalently,
\[
 b_s=\sum_{t=s}^{2^{20}-1}c_tX^{s-t-1}+X^s R_{i+20},
 \qquad b_{2^j}=X^{2^j}R_{i+j}\quad(0\le j\le20).
\]
The second equality follows since codes below $2^j$ count precisely
$Y_{i+j}$. In \eqref{eq:div} take the first $i$ indices together with
the indices selected by $s$. Their sum of $l+1$ is
$\Lambda-2^{20}K+s\Lambda$ up to $20(1+2^{-65}\Lambda)$.
Using \eqref{eq:height}, the $c_s$ and hence the $b_s$ are dyadic
with denominators at most $X^{1/1000}$. Conversely the probability of
using several prescribed small arcs is at most the product of their
$2^{-g_j}$, by conditioning successively in backwards chain order.
Thus $c_s\le X^{1+1/1000}$. By \eqref{eq:R},
$0<R_{i+20}\le X^{-2^{20}+1/1000}$, so $0<b_s\le X^{1/100}$.

Order the digits by position in the chain. Two nonconsecutive digits
have a fixed intervening interval when all other digits are fixed.
Every path in this face of the cube uses its prescribed small arc
or, if that choice is zero, passes through the same interior vertex.
Indeed none of the first $i$ arcs can skip it and the other nineteen
intervals have disjoint interiors. The parts on opposite sides of this
arc or vertex combine freely. Thus the four path counts form a matrix
of rank one. Multiplication by $X^{s+1}2^{-n}$ preserves this property,
since the sums of the codes on the diagonals agree.
Now \Cref{lem:cube} gives the asserted squarings, and
$Q_{i+j+1}=(R_{i+j}-R_{i+j+1})/(1-R_{i+j})$ gives the other equality.
\end{proof}

\begin{proof}[Proof of \Cref{prop:factors}]
Exclude spans within $100$ of another span, and the intervals
interacting with either of them. These exclusions are few. Where
\eqref{eq:regular} holds, $l_{i+1}-l_i>0.19S_i$ by the estimate in
\Cref{lem:local}. Thus only the exceptions to \eqref{eq:regular}
and their immediate neighbours in span order need be considered.

Take twenty restorations as in \Cref{lem:square} avoiding these
exclusions. Some three consecutive ones satisfy \eqref{eq:square}.
Their $Q$ values are $Q,Q^2,Q^4$. If the first has an earlier
interacting neighbour, \Cref{lem:local} writes $Q$ as a power of two
times $1+\eta$, with $0<\eta\le2^{-15}$. The next relative errors
lie in $[2\eta,3\eta]$ and $[4\eta,5\eta]$. The nearby power of two
is unique, so all three have earlier interacting neighbours, and
\eqref{eq:interaction} makes their least spans differ by less than
$100$. The exclusions force these neighbours to be the same interval,
which cannot abut three others. Thus the first $Q$ is a power of two
and so is the remainder just after this restoration.

Suppose next that $R_{j-1}$ is a power of two and write $l=l_j$.
Within the twenty restorations, \eqref{eq:R} and \eqref{eq:regular}
give $0<R_j\le2^{-1.9l}$. Hence
\[
 R_{j-1}=\frac{Q_j+R_j}{1+Q_j},\qquad
             \frac34< R_{j-1}/x_j<\frac54
\]
by \Cref{lem:local}. The two powers of two coincide. Solving for
$Q_j$ gives $|Q_j/x_j-1|\le2^{-0.8l}$. Any earlier interacting
neighbour has span at most $l_{j-1}\le0.6l$, contradicting
\eqref{eq:interaction}. Thus $Q_j=x_j$ and $R_j=R_{j-1}^2$.
Induction proves \eqref{eq:exact} at the last restoration.

Apply this conclusion at every possible last index. For each
interacting pair the later index in span order must be exceptional.
Discard its partner too. The count starts with at most
$2^{140}K+2^{35}K$ exceptions. Enlarging by one neighbour on each
side in span order and at most two interacting neighbours, excluding
the at most $21$ possible last indices affected by each exception
and the end indices, and adding interacting partners once more gives
fewer than $2^{300}K$ exceptions.

If a preceding interval abuts a remaining one, its $\eps$ is two,
since an interaction is excluded. Thus the first $\gG$ step doubles
$U$, giving $A=2^l U$. If $\eps=2$ the segment ends at $A'$,
giving $(2^l+1)U$. If $\eps=1$ it ends one step later, giving
$(2^{l+1}+1)U$. In this case no abutting small arc uses $A'$, and
using $A$ instead would have given a forbidden pair. No outside arc
has an endpoint in the interior in either case. This proves all
the assertions about the segments.
\end{proof}

\subsection{Collecting the geometric sums}\label{sec:runs}

Call the segments of \Cref{prop:factors} \emph{ordinary} and the
remaining $\gF$ steps exceptional. Contract each ordinary segment
to an arc of weight $1+2^w$. Its $2^w$ paths avoiding the small arc
will be called its main paths. Merge parallel arcs at other $\gG$
steps into an arc of weight two, retaining both arcs at $\gB$ steps.
Call this the reduced graph. An uncontracted $\gG$ step with distinct
parents must have a $\gB$ step or an exceptional step in the preceding
level. Indeed the only other possibility, $\eps=1$ at the end of an
ordinary segment, was contracted. There are consequently fewer than
$2^{320}K$ vertices of indegree or outdegree greater than one, counting
also parents where paths diverge. The number $\sk$ of reduced paths
is less than $2^{2^{330}K}$.

Each reduced path contributes a summand in \eqref{eq:sumprod}, with
$a_\pi$ the number of uncontracted doublings on the path. By
\eqref{eq:exact} and monotonicity of $Y_i$, successive ordinary widths
at least double, with equality for consecutive ordinary restorations.
Divide them into maximal intervals of consecutive ordinary restorations.
Cut further whenever the set of reduced paths traversing a segment
changes. We call each resulting interval a \emph{run}. In particular
a path traverses either all or none of a run, regardless of the order
of its segments along the chain.

By \Cref{lem:alternations} the number of runs is at most
\[
 (1+2^{300}K)\bigl(1+\sk(10P_0)^{2\sk+10}\bigr),
       \qquad P_0=1000(\sk+1).
\]
Its double logarithm is less than $q^{10}/2$ by $K<3q^4$. Thus the
number of runs and exceptional steps together is less than $D_0/10$.
Some interval $(D_j,D_{j+1})$, $0\le j<D_0$, contains no run length.
Write
\[
 \Phi=D_j,\qquad \Phi_a=E^{\circ a}(\Phi),\qquad G_*=\Phi_{20}.
\]
The short runs have length at most $\Phi$ and the long ones length
at least $G_*$. Number the long runs in span order from $1$ to $r$.
For run $i$ write $L_i$ for its length, $A_i$ for its first width and
$B_i=2^{L_i}A_i$ for twice its last width. Its last segment in span
order will be called its \emph{terminal segment}. Put $A_{r+1}=n$.
The restorations between run $i$ and run $i+1$ form transition $i$,
including the initial and final transitions $0,r$.

\begin{lemma}\label{lem:scales}
There is at least one long run, and
\begin{equation}\label{eq:scales}
 r<\Phi,\qquad A_1<\Phi_1,\qquad
 B_i\le A_{i+1}\le\Phi_1 B_i,\qquad
 \left|c-\sum_iL_i\right|\le\Phi^3 .
\end{equation}
The spans in transition $i\ge1$ belong to $[B_i/3,\Phi_1B_i]$.
\end{lemma}
\begin{proof}
Fewer than $\Phi^2$ restorations are outside the long runs. Since
$|b-c|\le2^{15}K$ and $c>\Phi^3$, this gives existence and the last
bound. By \Cref{lem:span}, $S$ increases by a factor at most six
per restoration. Immediately after the last segment of run $i$ it is
at most $5B_i$, by \eqref{eq:regular} for this segment. The next
first width is at most five times the preceding $S$, and at the very
end $n\le S_b$. Thus $25\cdot6^{\Phi^2}$ suffices for the upper ratio.
The same estimate starting from $S_0=2^{20}K$ bounds $A_1$.
For the lower ratio use \eqref{eq:exact}. The span bounds follow by
the span order and $w-l\in\{0,1\}$, using $H\le n+2^{15}K$ at the
last transition and the slack in the upper ratio.
\end{proof}

Divide all counts by $2^n$. Equivalently weight an arc from $x$ to $y$
by its former weight times $2^{\lev(x)-\lev(y)}$, and multiply the
complete sum by $2^{H-n}$. A doubling now has weight one, an ordinary
segment weight $1+2^{-w}$. Expand the binomials of the short runs,
keeping each long run as a geometric sum. A reduced path with the
specified choices in the short runs gives a \emph{term}
\begin{equation}\label{eq:term}
 2^{-d_\pi}\prod_{j\in I_\pi}
       \frac{1-2^{-B_j}}{1-2^{-A_j}},
\end{equation}
where $I_\pi$ now indexes the long runs traversed. The exponent $d_\pi$
is $n-H$ plus the spans of exceptional small arcs used, the widths
selected in short runs, and the level differences of the unmerged arcs
of $\gB$ and $\gG$ used. For subpaths we omit the common $n-H$.
The product in \eqref{eq:term} follows by telescoping
$(1-x)(1+x)=1-x^2$.

During a transition take any stage at which the normalized count is
$1-2^{-U}$ with $U$ integral. We call $U$ a truncation width. Both
ends of transition $i\ge1$ have this form, with widths $B_i,A_{i+1}$.
For a partial restoration omit the factors of later long runs and
allow only the choices already restored. Subtracting the count at
the beginning of transition $i$ and multiplying by $2^{B_i}$ gives
\begin{equation}\label{eq:transition}
 1-2^{-(U-B_i)}
   =\sum_{\pi}2^{B_i-d_\pi}
       \prod_{\substack{j\in I_\pi\\j\le i}}
                  \frac{1-2^{-B_j}}{1-2^{-A_j}} .
\end{equation}
The sum is over the newly admitted terms, each using a small arc of
this transition. They traverse every later long run, since skipping
its terminal segment would require an arc longer than any restored
so far, by \Cref{lem:scales}.

\section{The incidence matrix in the exponents}\label{sec:matrix}

We next vary $B_1,\ldots,B_r$ independently in \eqref{eq:transition}.
The identity $B_i=2^{L_i}A_i$ will be used only when returning to the
integer values. Two different sets of linear relations arise, first
between widths and then between exponents of powers of two in $n$.

\subsection{Linear relations between widths}\label{sec:relations}

For a finite list of integers including $1$, give each a symbol.
Form the rational vector space on the symbols modulo the linear
relations which hold for the integers and have integral coefficients
of absolute value at most $H_0$. Denote the symbol of $1$ by $\one$.
Evaluation at the integers is a linear functional on this space.
Two elementary facts explain our choice of $H_0$.

First, with $d$ symbols, dependence among any specified symbols in
the quotient gives an integer relation among them of height at most
$d!H_0^d$. Indeed take a basis of relation rows and adjoin the
specified unit rows. In a minimal dependence the signed maximal
minors give the coefficients. The same bound by Cramer's rule applies
to the numerators and denominators of coordinates in a basis of
original symbols.

Second, in a vanishing sum of at most $M$ signed powers of two with
integral exponents, split the sorted exponents at gaps greater than
$2\log M$. Each group sums to zero. After shifting all exponents to
be nonnegative, the lowest group is divisible by the smallest power
in the next group and has smaller absolute value. Proceed by induction.
If the differences within groups are preserved, every group still
sums to zero, since its terms acquire a common factor.

For the first space $\Vone$ take $H_0=\Phi_3$. Include $1$, the
widths $A_i,B_i,n$, all truncation widths, the widths of short runs,
$n-H$, and all exponents of terms and subpaths with the long factors
removed. Include also the levels of the ends of terminal segments,
the levels and spans of exceptional and $\gB$ steps and the levels
of their parents. Finally include the levels of the $\gG$ steps
missed on the path following large parents backwards, and of their
parents. At most $m_{\gB}$ such steps are missed, since only a large
$\gB$ arc can cross a level in place of its $\gG$ step.
There are fewer than $\Phi_1$ symbols. Indeed nonzero contributions
to subpath exponents come only from branch vertices and the fewer
than $\Phi^2$ short factors, giving fewer than $2^{\Phi^3}$ different
sums. No individual internal width of a long run is required.

\begin{lemma}\label{lem:evaluation}
The symbols $\one,B_1,\ldots,B_r$ are independent in $\Vone$.
For every real linear evaluation sending $\one$ to $1$, the identity
summing \eqref{eq:term} to $1-2^{-n}$, the truncated identities
and their differences hold whenever the denominators are nonzero.
\end{lemma}
\begin{proof}
The determinant bound above is less than $\Phi_4$, whereas
$B_1\ge2^{G_*}$ and $B_{j+1}\ge2^{G_*}B_j$. This proves independence.
Clear denominators in each identity. The number of signed powers is
less than $\Phi_2$, since the numbers of branch vertices, short
factors and denominators are each below $\Phi^3$. The span of each
group in the preceding splitting argument is less than $\Phi_3$.
The equations giving the differences as multiples of $\one$ have
coefficients bounded by $\Phi_3$, so they persist under evaluation.
\end{proof}

Extend the independent symbols to a basis of original symbols.
We call the coefficient of $B_j$ the $j$th coordinate. For sums
of fewer than $\Phi_1$ signed symbols the numerators and a common
denominator are bounded by $\Phi_5$, by the same determinant estimate.
Consequently in $\langle\one,B_1,\ldots,B_r\rangle$ the highest
nonzero coordinate determines the sign of the integer value and,
if its index is $j$, its absolute value is between $B_j/\Phi_6$ and
$\Phi_6 B_j$. With no such coordinate it is less than $\Phi_6$.

\begin{proposition}\label{prop:positive}
In $\Vone$ the width at the end of transition $i$ has the form
\begin{equation}\label{eq:recurrence}
 A_{i+1}=k_i B_i+\sum_{0\le p<i}h_{pi}B_p,\qquad
 B_0=\one,\quad k_i\ge1,\quad h_{pi}\ge0 .
\end{equation}
The same holds for every truncation width of the transition, and all
coefficients are nondecreasing with the stage. For a term on the right
of \eqref{eq:transition}, $d_\pi-B_i$ belongs to
$\langle\one,B_1,\ldots,B_i\rangle$ with nonnegative $B$-coordinates.
\end{proposition}
\begin{proof}
By \eqref{eq:scales}, $A_1$ is a fixed positive multiple of $\one$.
Inductively give $B_1,\ldots,B_i$ arbitrary positive values and all
other basis symbols apart from $\one$ arbitrary real values. Every
$A_j$ for $j\le i$ is positive by induction. The right side of
\eqref{eq:transition} is nonnegative, so $U-B_i\ge0$ under every
such evaluation. Varying the unrestricted variables, sending one
positive variable to infinity, and sending all to zero give in turn
the span assertion for $U$, the coefficient inequalities and the
constant inequality. Differences of truncated counts are sums of
positive terms, giving monotonicity.

Each term individually is at most one. An unrestricted coordinate
of $d_\pi-B_i$, or a negative $B$-coordinate, would allow its
exponential to tend to infinity. The denominators are at most one
and the numerators stay positive and bounded away from zero in the
corresponding variation. This proves the last assertion.
\end{proof}

\subsection{Linear relations between exponents}

Return to the integer widths and substitute $B_j=2^{L_j}A_j$ in
\eqref{eq:recurrence}. Put
\[
 u_p=\sum_{j\le p}L_j,\qquad v_i=\sum_{j>i}L_j,\qquad u_0=v_r=0.
\]
Following the $k_jB_j$ terms throughout gives
$A_1(\prod_j k_j)2^{u_r}$ in $A_{r+1}=n$. Taking $h_{pi}B_p$
instead at one place omits the interval $(p,i]$ of indices and
gives exponent $u_p+v_i$. Further substitutions can only omit
disjoint intervals. All coefficients are positive.

For $\Vtwo$ use the symbols $\one,u_p,v_i,c,\alpha_a,\beta_b$ with
$H_0=\Phi_{10}$ in the construction of \Cref{sec:relations}, then
quotient further by $\langle\one\rangle$. Write bars for the resulting
classes. This time nearby exponents should be identified, since their
difference can be absorbed into a coefficient.

\begin{lemma}\label{lem:inc}
The $\bar\alpha_a,\bar\beta_b,\bar c$ are independent, the $\bar u_p$
are pairwise distinct and so are the $\bar v_i$. We have
$\bar u_r=\bar c$ and
\begin{equation}\label{eq:support}
 \{\bar u_p+\bar v_i:h_{pi}>0\}
       =\{\bar\alpha_a+\bar\beta_b:a\sim b\}.
\end{equation}
Every pair on the left satisfies $u_p+v_i<c/4$.
\end{lemma}
\begin{proof}
There are at most $(r+1)^r<\Phi_1$ terms in the expansion. Each
uses at most $\Phi$ coefficients from \eqref{eq:recurrence} and
$A_1$, of numerator and denominator at most $\Phi_4$. Using the
product of the denominators as common denominator, it and the
resulting integer coefficients are below $\Phi_6$. Compare with
\eqref{eq:construction} by splitting at gaps greater than $\Phi_7$.
As in \Cref{lem:evaluation} each group sums to zero after subtraction
and has spread less than $\Phi_8$. Positivity requires terms from
both expansions in every group.

By \eqref{eq:scales} the leading exponent $u_r$ is grouped with $c$.
Omitting even one $L_j$ decreases it by at least $G_*$. Every other
exponent must therefore be within $\Phi_8$ of some $\alpha_a+\beta_b$,
hence below $c/4$. In particular each individual omission removes
more than $2c/3$ from $u_r$. Two such omissions cannot be disjoint.
Thus precisely the single omissions account for the lower terms,
proving \eqref{eq:support} in the quotient.

The determinant bound of \Cref{sec:relations}, including the unit row
for $\one$, is now less than $\Phi_{12}$. A dependence among the
indicated powers of $T$ would give an integer relation with constant
and coefficients below this bound. This is impossible since
$T\ge D_{j+20}$ for $\Phi=D_j$. Likewise two different partial sums
on the same side differ by at least $G_*$, so their classes are distinct.
\end{proof}

Let $i_0$ be the first index $i$ with some $h_{pi}>0$.
Call $1,\ldots,i_0-1$ low indices and $i_0,\ldots,r$ high indices.
The omission at $i_0$ gives $u_{i_0}>2c/3$, so $h_{pi}>0$ implies
$p=0$ or $p$ low. Thus the nonleading coefficients in
\eqref{eq:recurrence} form a matrix with rows $0\le p<i_0$ and
columns $i_0\le i\le r$. We call $p$ active in $i$ when $h_{pi}>0$.
At a truncation of the column we use the coefficients there instead.

\section{Paths in an integer box}\label{sec:box}

We now interpret the two indices of a nonzero matrix entry. The
row is the last low terminal segment traversed by a path, while
the column specifies the transition that admits the path.
The order needed in \Cref{prop:order} will come from a second path,
this time in the lattice of low coordinates.

\begin{lemma}\label{lem:prefix}
For $j<i_0$ a path traversing run $j+1$ traverses run $j$.
\end{lemma}
\begin{proof}
In the full sum of \eqref{eq:term} let $B_j$ tend to zero from above
with the other $B$'s fixed and positive. Since $A_{j+1}=k_j B_j$,
the factor for $j+1$ has a pole. Only the numerator for $j$ can
cancel it in that term. Positivity and boundedness of the whole
sum prove the claim.
\end{proof}

Let $\cL$ be the union of the paths available just before run $i_0$
begins, in the reduced graph. Equivalently, forbid the exceptional
small arcs in high transitions and the small choices of their short
runs, representing long runs by their main paths. Every such path
traverses every terminal segment. The spans available cannot skip a
high terminal segment, by \Cref{lem:scales}, and \Cref{lem:prefix}
then forces the low ones. In particular the terminal segments occur
in a fixed chain order on $\cL$, which may differ from their order
by width.

\begin{lemma}\label{lem:box}
For $s<i_0$ put $X_s=2^{-B_s}$ and
$\Gamma_s(X)=(1-X^{k_s})/(1-X)$. Then $k_s$ is a positive integer,
and with long factors removed we have
\begin{equation}\label{eq:box}
 \sum_{\pi\in\cL}2^{-d_\pi}=(1-2^{-A_1})
       \prod_{s<i_0}\Gamma_s(X_s),\qquad
 \cB=\prod_{s<i_0}\{0,\ldots,k_s-1\}.
\end{equation}
The low coordinates of each such $d_\pi$ lie in $\cB$, and apart from
the constant all its other coordinates vanish.
\end{lemma}
\begin{proof}
Divide the truncated sum $1-2^{-A_{i_0}}$ by the common factors
of the low runs. Inserting $A_{s+1}=k_s B_s$ gives \eqref{eq:box}.
Fix the other variables and multiply by $1-X_s$. In a finite sum of
monomials multiplied by $1-X_s$, the coefficients sum to zero in
each exponent class modulo $\Z$. On the right this forces
$k_s\in\Z$, since the factor is $1-X_s^{k_s}$. Here distinct real
powers are independent, as is seen by dividing by the least power
and letting the variable tend to zero. Applying this in each variable
and using positivity now identifies the possible coordinates with
the support of the product of the geometric sums in \eqref{eq:box}.
\end{proof}

\subsection{Omitted terminal segments}

\begin{lemma}\label{lem:skip}
For every $h_{pi}>0$ some path omits exactly the terminal segments
$p+1,\ldots,i$.
\end{lemma}
\begin{proof}
In \eqref{eq:transition} at $U=A_{i+1}$ send $B_i,B_{i-1},\ldots,B_{i_0}$
to zero in this order. A term traversing any of these runs disappears
at the largest such index $t$. At that stage $A_t$ still has a
positive value because it uses only earlier variables and the constant.
The exponential stays bounded by \Cref{prop:positive}. Every surviving
term traverses a prefix of low runs and all runs after $i$. For a
nonempty prefix ending at $t$ its product simplifies to
\begin{equation}\label{eq:prefix}
 \frac{1-X_t}{(1-2^{-A_1})\prod_{s<t}\Gamma_s(X_s)} .
\end{equation}
For $p>0$ now send all low $B$'s except $B_p$ to zero. Without a
prefix ending at $p$ only the empty prefixes would remain. Their
sum is nonincreasing in $B_p$ by \Cref{prop:positive}, while
$1-2^{-h_{0i}-h_{pi}B_p}$ is strictly increasing. For $p=0$ let all
low $B$'s tend to zero. The limit $1-2^{-h_{0i}}>0$ requires an
empty prefix.
\end{proof}

Let $\cP$ consist of steps with $g_j\ge q$ whose small arc is never
used on a path traversing every terminal segment. A small choice
within a segment counts as traversing it.

\begin{proposition}\label{prop:rank}
All steps of $\cP$ are exceptional, and $|\cP|\ge2m-1$.
The numbers of distinct active rows and of columns with active rows
are each at most $2^{300}K$.
\end{proposition}
\begin{proof}
Following large parents passes through all ordinary segments, since
a large arc cannot skip one. Within any one of them we may take
the small arc instead. Thus no ordinary step belongs to $\cP$.
If a path skips a terminal segment, exactly one outside arc crosses
it completely. Such an arc is exceptional and belongs to $\cP$,
by its span of at least $B_1/2-1$ and \eqref{eq:height}.
Consequently the vector recording omitted segments is a linear
function of the indicator of selected small arcs in $\cP$.

Weight its coordinates by $\bar u_j-\bar u_{j-1}$ and sum.
By \Cref{lem:skip,lem:inc} the image contains every vector
$\bar c-\bar\alpha_a-\bar\beta_b$ for $a\sim b$. These span a space
of dimension $2m-1$. Indeed the incidence graph on copies is connected,
so differences give all differences of point vectors and all differences
of line vectors. Adjoining one original vector adds one dimension.
This proves the lower bound. For the final assertion, the least and
greatest indices skipped by a path in \Cref{lem:skip} are respectively
the least and greatest crossed by some selected arcs in $\cP$.
Each arc supplies at most one index of either kind.
\end{proof}

\subsection{The order of rows in a column}\label{sec:flow}

Fix a column $i$ with $h_{0i}=0$. At any truncation in this column,
by monotonicity we may write
\[
     U=k B_i+\sum_{1\le s<i_0}h_s B_s,\qquad
       k\ge1,\qquad 0\le h_s\le h_{si}.
\]
Use $X^f=\prod_s X_s^{f_s}$. The next specialization of the same
identity keeps information about the order of the rows.

\begin{lemma}\label{lem:column}
There is an identity with positive weights $\omega_\pi$
\begin{equation}\label{eq:column}
 1-X^h=\sum_\pi\omega_\pi X^{f_\pi}
           \frac{1-X_{p(\pi)}}{\prod_{s<p(\pi)}\Gamma_s(X_s)} .
\end{equation}
The terms are precisely those in \eqref{eq:transition} that omit
terminal segment $i$ and for which $d_\pi$ has no nonzero high
coordinate except at $i$. They omit $i_0$ and traverse a nonempty low
prefix ending at $p(\pi)$. Here $f_\pi$ is the low part of $d_\pi$.
The rows occurring are exactly those with $h_s>0$, and $h$ is integral.
\end{lemma}
\begin{proof}
Send $B_i$ to zero, then send $B_{i_0},\ldots,B_{i-1}$ to infinity
simultaneously. The first limit removes terms traversing $i$. For
$i_0<j<i$ the factor of run $j$ tends to one by $A_j\ge B_{j-1}$.
For $j=i_0<i$ it tends to $1/(1-2^{-A_{i_0}})$. By
\Cref{prop:positive} the exponential kills exactly the terms with
some earlier positive high coordinate. These limits give the stated
description of the survivors.

If a surviving term traversed $i_0$, all low factors would occur,
and the extra denominator $1-2^{-A_{i_0}}$ would cancel the remaining
numerator of their product. As all low $B_s$ tend to zero this term
would have a positive limit, whereas $1-X^h$ tends to zero. The
same contradiction excludes an empty prefix, including when there
are no low indices. Now \eqref{eq:prefix} gives \eqref{eq:column}
with positive constants absorbing the constant exponents.
Letting every $X_s$ except $X_p$ tend to one leaves $1-X_p^{h_p}$
equal to $1-X_p$ times a positive sum for row $p$, or zero if the
row is absent. The argument modulo $\Z$ of \Cref{lem:box} proves
integrality and the assertion on active rows.
\end{proof}

\begin{corollary}\label{cor:flow}
For every term in \eqref{eq:column}, with $p=p(\pi)$, put arcs
of weight $\omega_\pi$ at
\begin{equation}\label{eq:arc}
 z=f_\pi+\sum_{s>p}b_s e_s\ \longrightarrow\ z+k_p e_p,
       \qquad b_s\in\{0,\ldots,k_s-1\}.
\end{equation}
All $f_\pi$ are integral. In every residue class modulo the $k_s$
there is a directed path from its unique point of $\cB$ to its
unique point of $\cB+h$. With zero residues in the active coordinates,
every such path uses every active row.
\end{corollary}
\begin{proof}
Multiply \eqref{eq:column} by $\prod_s\Gamma_s(X_s)$. Since
$(1-X_p)\Gamma_p(X_p)=1-X_p^{k_p}$, comparison of coefficients
gives outgoing weight minus incoming weight at $z$ equal to
$\ind_{\cB}(z)-\ind_{\cB+h}(z)$. Initially we may take the vertices
in rational space. Every arc increases one coordinate and the graph
is finite, so by positivity each arc extends backwards to a point
of $\cB$ and forwards to a point of $\cB+h$. All displacements are
integral, proving integrality. Conservation in a residue class gives
the required path, possibly empty. In an active coordinate of residue
zero it goes from $0$ to $k_s\lceil h_s/k_s\rceil>0$.
\end{proof}

\begin{example}\label{ex:box}
For $k_1=2$, $k_2=3$ and $h=(1,2)$ consider the identity
\[
 1-XY^2=(1-X)+(X+X^2)(1+Y)\frac{1-Y}{1+X}.
\]
Here $X=X_1$, $Y=X_2$ denote the two variables in
\eqref{eq:column}. Multiplying by $(1+X)(1+Y+Y^2)$ gives
\[
 (1-XY^2)(1+X)(1+Y+Y^2)
   =(1-X^2)(1+Y+Y^2)+(X+X^2)(1+Y)(1-Y^3).
\]
The first summand on the right gives three steps in direction $e_1$,
the second four in direction $e_2$. The class $(0,0)$ modulo $(2,3)$ gives the path
$(0,0)\to(2,0)\to(2,3)$, so row $1$ precedes row $2$. The class
$(1,2)$ gives the empty path at the common point of the two boxes.
See \Cref{fig:box}.
\end{example}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.68cm,y=.76cm,>=stealth,every node/.style={font=\small}]
\draw[rounded corners=3pt] (-.23,-.38) rectangle (1.23,2.48);
\draw[dashed,rounded corners=3pt] (.77,1.56) rectangle (2.23,4.38);
\node[left] at (-.35,1) {$\cB$};
\node[right] at (2.35,3) {$\cB+h$};
\foreach \j in {0,1,2} \draw[->,shorten >=2pt] (0,\j) to[bend left=11] (2,\j);
\foreach \i in {1,2} {
  \draw[->,shorten >=2pt] (\i,0) to[bend left=24] (\i,3);
  \draw[->,shorten >=2pt] (\i,1) to[bend right=24] (\i,4);}
\draw[->,very thick,shorten >=2pt] (0,0) to[bend left=11] (2,0);
\draw[->,very thick,shorten >=2pt] (2,0) to[bend left=24] (2,3);
\foreach \i in {0,1} \foreach \j in {0,1,2} \fill (\i,\j) circle(1.7pt);
\foreach \i in {1,2} \foreach \j in {2,3,4} \fill (\i,\j) circle(1.7pt);
\fill (2,0) circle(1.7pt); \fill (2,1) circle(1.7pt);
\node[below] at (0,-.25) {$(0,0)$};
\node[below] at (2,-.25) {$(2,0)$};
\end{tikzpicture}
\caption{The seven arcs of \Cref{ex:box}. The heavy path belongs to the
zero residue class. Only the marked points are vertices.}
\label{fig:box}
\end{figure}

Within a transition the stages immediately before and after any
maximal block of consecutive exceptional steps have integral widths,
by \eqref{eq:exact} or the end widths. An ordinary restoration doubles
the width and hence all its coefficients. A row can therefore become
active only in one of these blocks. Group the rows of each column by
the block in which they first become active, using the truncation
immediately after that block. If $d_i'$ is the number of exceptional
steps in transition $i$, then
\begin{equation}\label{eq:groups}
  \#\{\text{groups of column }i\}\le d_i',\qquad
             \sum_i d_i'\le2^{300}K .
\end{equation}
For a group we will compare its own coordinates and all coordinates
still inactive. The widths of the preceding ordinary restorations
in this transition vanish in these coordinates, by monotonicity.

\section{Recovering the points and lines}\label{sec:classes}

For each of the $m(q+1)q^2>q^7$ incidences choose one representing
pair $(p,i)$ in \eqref{eq:support}. Within each plane we want the point copy to depend only on the
row and the line copy only on the column. We obtain this property by
translating the vectors on the two sides in opposite directions.

Let $\cX$ be the set of the $\bar u_p$ and $-\bar v_i$ used.
By \Cref{prop:rank} its size $N_0$ is below $Zq^4$. Extend the
$\bar\alpha_a,\bar\beta_b$ to a basis of $\Vtwo$ and call these two families the unit vectors. Join two vectors if their difference
is plus or minus a unit vector. Each chosen pair determines two
paths of length two from $\bar u_p$ to $-\bar v_i$, subtracting
the incident unit vectors in either order. The degree of an
intermediate vertex counts its neighbours in $\cX$.

\begin{lemma}\label{lem:translation}
At most $2qN_0\log N_0$ chosen pairs have both intermediate
vertices of degree less than $q$. The sum of the degrees of the
intermediate vertices of degree at least $q$ is less than
$100N_0\lambda$.
\end{lemma}
\begin{proof}
Work in each coset of the lattice generated by the unit vectors.
Recursively split the points by a coordinate taking different values,
cutting strictly between two values, until singletons remain.
Charge a separated pair to its endpoint in the smaller part. Change
the separating coordinate first. There are at most two directions
and fewer than $q$ choices of the second neighbour if both
intermediate vertices have degree below $q$. Each endpoint is
charged at most $\log N_0$ times in this recursion, with at most
$2q$ pairs per split. The same argument gives at most $2N'\log N'$
adjacent pairs among any $N'$ points.

Write $\cW$ for the intermediate vertices of degree at least $q$.
Two distinct neighbours have at most two common neighbours, so
$|\cW|\le N_0^2$. Applying the adjacency bound to $\cX\cup\cW$ gives
\[
 q|\cW|\le\sum_{z\in\cW}\deg z
       \le4(N_0+|\cW|)\log(N_0+|\cW|).
\]
By \eqref{eq:size} this implies $|\cW|\le N_0$ and the asserted sum.
\end{proof}

Assign each pair having an intermediate vertex in $\cW$ to one
such $z$ and group pairs by $z$ and the side subtracted first.
In each class, interchanging points and lines if necessary, we have
\begin{equation}\label{eq:class}
    \bar u_p=\bar\alpha_a+z,\qquad \bar v_i=\bar\beta_b-z .
\end{equation}
Thus the rows and columns in one class correspond injectively to
point and line copies. Moreover, for \emph{any} row and column of
the class,
\begin{equation}\label{eq:incident}
        h_{pi}>0\quad\Longrightarrow\quad P(p)\in L(i).
\end{equation}
Indeed \eqref{eq:class} identifies their sum, and independence in
\Cref{lem:inc} identifies the two copies. This also holds when the
pair was assigned to a different class or was never chosen.

\begin{proposition}\label{prop:classes}
After discarding fewer than $q^{6.8}$ of the original incidences,
each remaining row and column belongs to just one class,
$1\le p<i_0-1$, and every remaining column has $h_{0i}=0$.
\end{proposition}
\begin{proof}
By \Cref{lem:translation}, summing the numbers of rows and columns
over the classes gives less than $Z^2q^4\lambda$. Discard classes
with fewer than $q^{11/4}$ rows or columns. This loses at most
$Z^2q^{4+11/4}\lambda$ pairs and leaves at most
$Z^2q^{5/4}\lambda$ classes. Two different translations share at
most one endpoint on a given side, since a nonzero difference of
unit vectors determines both. The opposite orders at the same
translation share none on a given side. Remove endpoints shared
by classes. Counting each occurrence in a class and using the
degree bound $2q^3$ within a class costs at most
$4 Z^4q^{5/2}\lambda^2\cdot2q^3$ pairs.

If $h_{0i}>0$, then $\bar\beta_b-z=\bar\alpha_{a'}+\bar\beta_{b'}$
with $a'\sim b'$. When $b\ne b'$, the unique positive coordinate of
$z$ determines $b$, costing at most one column per class. Otherwise
$z=-\bar\alpha_{a'}$ and all the corresponding lines pass through
the same point. Its copies cost at most $q^2$ times the number of
columns, while every other row can use just one such line, hence at
most $q^2$ columns. The total cost is at most
$2 Z^2q^{5/4}\lambda q^3+Z^2q^6\lambda$. Removing rows $0,i_0-1$
costs at most $4q^3$ more. Together with the initial omissions in
\Cref{lem:translation}, these bounds give the assertion by
\eqref{eq:size}.
\end{proof}

We regard different classes as disjoint copies of the plane, as
in \Cref{sec:order}. When counting ranks we also use the original
plane. An incidence of two original copies has been chosen only once,
even if an individual copy occurs in several classes.

\section{Excursions from the common subgraph}\label{sec:exc}

The rows of a column occur on lattice paths by \Cref{cor:flow}.
To apply \Cref{prop:order} we need labels whose number is comparable
with the number of point and line copies. We shall use vertices of
the addition chain. The reason there are few relevant vertices is
that $K$ exceeds the rank bound of \Cref{prop:rank} by only $q^3$.

\subsection{Arcs on paths traversing every terminal segment}

\begin{lemma}\label{lem:recount}
At $z=10$ we have
\begin{equation}\label{eq:recount}
 m_{\gB}<2^9q^3,\qquad b-|\cP|\le c+2^{11}q^3,\qquad
 |\cP|\le K+2^{12}q^3 .
\end{equation}
Of the subsets of $\gF\setminus\cP$ at least a proportion
$2^{-2^{13}q^3}$ occur as the exact set of small choices in $\gF$
of a path.
\end{lemma}
\begin{proof}
A reduced path omitting one terminal segment misses at least $G_*$
ordinary factors of \eqref{eq:sumprod}. Its binary weight is at most
$2^{b-G_*}$. As $\sk<2^{2^{330}K}$, the total contribution of all
such paths has binary weight less than $2^{c-2}$. By subadditivity
the number of paths traversing all terminal segments has weight at
least $2^{c-1}$. These are exactly the paths avoiding the small arcs
in $\cP$, by the crossing argument of \Cref{prop:rank}.

Use \eqref{eq:weight} now with $z=q$. The set $\cP$ lies in $\gF(q)$,
so
\[
 c-1\le b(q)-|\cP|+\log(1+6(q+1)m_{\gB}(q)).
\]
Combining with \eqref{eq:count} yields
\[
 D(q)\le K-|\cP|+1+J(q)+\log(1+6(q+1)m_{\gB}(q)).
\]
By \Cref{prop:rank}, $K-|\cP|\le q^3$. With \eqref{eq:tail} this
gives $D(q)\le10q^3$, hence $m_{\gB}(q)\le40q^3$. The latter set
contains $\gB(10)$ and all steps with $10\le g_j<q$, so
$J(10)<2^9q^3$ as well. Applying \eqref{eq:count} and the preceding
weight estimate again at $z=10$ proves \eqref{eq:recount}. Dividing
$2^{c-1}/(1+66m_{\gB})$ by $2^{b-|\cP|}$ gives the claimed proportion.
\end{proof}

\begin{lemma}\label{lem:disjoint}
One may set aside at most $2^{20}q^3$ steps of $\gF\setminus\cP$
so that the remaining spans exceed $20$ and their level intervals
have disjoint interiors.
\end{lemma}
\begin{proof}
Let $t$ of these steps have span at most $20$. Fix the choices on
all the others and forbid the small arcs in $\cP$. In the proof of
\Cref{lem:choices} set aside also the boundaries crossed by these
$t$ arcs and the boundaries with one of their steps in the lower
level. Counting the $t$ choices themselves leaves at most
$22t+66m_{\gB}$ unfactored choices. Thus
\[
 2^{c-1}\le2^{b-|\cP|-t}(1+22t+66m_{\gB}),
\]
whence $t<2^{15}q^3$ by \eqref{eq:recount}. If a small parent
precedes the preceding step of $\gF\setminus\cP$, those two small
arcs are incompatible. As in \Cref{sec:factors} half the pairs
can be taken disjointly, each costing a factor $3/4$. By
\Cref{lem:recount} there are fewer than $2^{17}q^3$ pairs. Removing
the later step of each and the short spans suffices.
\end{proof}

For membership in $\cL$ expand each ordinary segment along its main
paths, still excluding small choices in high transitions. Write
\[
 \cD=\cP\ \cup\
 \{j\in\gF\setminus\cP:j\text{ is exceptional and its vertex is outside }\cL\}.
\]

\begin{lemma}\label{lem:dimension}
Fewer than $2^{28}q^3$ steps of $\gF\setminus\cP$ and at most
$m_{\gB}$ steps of $\gG$ lie outside $\cL$. In particular
\begin{equation}\label{eq:dimension}
                        |\cD|\le2m+2^{30}q^3 .
\end{equation}
\end{lemma}
\begin{proof}
The large-parent path belongs to $\cL$ and misses at most $m_{\gB}$
steps of $\gG$. After the exclusions of \Cref{lem:disjoint}, mark
remaining steps in the same or an adjacent level as either end of
an excluded small arc, a $\gB$ step or one of its parents, a $\gG$
step outside $\cL$, or the last vertex. Since the remaining spans
exceed $20$ and have disjoint interiors, each position marks at most
one step. Including the exclusions this accounts for fewer than
$2^{23}q^3$ steps.

Consider an unmarked step outside $\cL$ at level $s$. A path
avoiding the small arcs of $\cP$ that takes its small arc cannot
continue by large arcs in that level to the $\gG$ step in level
$s+1$. Otherwise it could join $\cL$ there, putting the step itself
in $\cL$. Nor is there a parent of a $\gB$ step in the level.
The path must use a further small arc of $\gF\setminus\cP$ starting
in level $s$. There is at most one such arc, since excluded parents
have been marked around and the remaining intervals have disjoint
interiors. Thus the choice is impossible or forces a specified other
choice. Each step occurs at most once in either role. Greedily taking
disjoint restrictions retains at least a third of them, each costing
a factor at most $3/4$. The proportion in \Cref{lem:recount} proves
the bound. Now use \eqref{eq:recount} and $K=2m+q^3-1$.
\end{proof}

\subsection{The high coordinates of a path}

Return to the reduced graph. An \emph{excursion} is a subpath outside
$\cL$ with both ends in $\cL$ and no interior vertex there. A single
arc outside $\cL$ is allowed. Choices within a contracted segment
do not change the reduced path. Every allowed arc ending in $\cL$
belongs to it, since the tail can be reached along large arcs.
Hence an excursion ends with an exceptional small arc of a high
transition. Its initial vertex is a parent of an exceptional step,
a $\gB$ step or a $\gG$ step outside $\cL$, since all ordinary segments
are on $\cL$. It follows from \Cref{prop:factors,lem:dimension} that
\begin{equation}\label{eq:endpoints}
 \#\{\text{possible endpoints of excursions}\}<2^{340}K.
\end{equation}
Both endpoint levels were included in $\Vone$. For an excursion from
$x$ to $y$ let $\Delta=\lev(y)-\lev(x)$. It contains no ordinary
segment. Its normalized exponent agrees with $\Delta$ up to a bounded
constant, and so does the sum of the spans of its exceptional small
arcs. Indeed the remaining level differences come only from $\gB$
steps and $\gG$ steps outside $\cL$, and sum to less than $2^{30}q^3$.
These equalities with constants hold in $\Vone$.

Let $V$ be the span of $\one$, the low $B_s$ and the exponents of
subpaths of $\cL$. Extend $\one$ and the low symbols by such exponents
to a basis of $V$. With the long factors removed, only low or initial transitions and
the unmerged branch choices contribute. Thus each such exponent
has absolute value below $\Phi_2 A_{i_0}$ by \eqref{eq:scales}. The high $B_j$ are independent modulo
$V$ by the determinant estimate of \Cref{sec:relations}, since
$B_{i_0}\ge2^{G_*} A_{i_0}$ and $B_{j+1}\ge2^{G_*}B_j$.
Adjoin them and extend to a basis of $\Vone$. Coordinates on the
span of $\one$ and all $B_j$ have not changed. Denote the projection
onto the high coordinates by $\prhigh$.

For sums of fewer than $\Phi_1$ signed symbols in
$V+\langle B_{i_0},\ldots,B_r\rangle$, the highest nonzero high
coordinate still gives the sign and magnitude bounds of
\Cref{sec:relations}. With high projection zero the absolute value
is below
\begin{equation}\label{eq:tiny}
              \Phi_6 A_{i_0}<B_{i_0}/\Phi_{12}.
\end{equation}

\begin{lemma}\label{lem:projection}
If the latest restoration used by an excursion belongs to transition
$j$, its distance $\Delta$ lies in $V+\langle B_{i_0},\ldots,B_j\rangle$
and has nonnegative high coordinates with $j$th coordinate at least
one. The same assertion holds for the span of its last arc, with $j$
replaced by the transition of that arc.
\end{lemma}
\begin{proof}
Insert the excursion alone between a prefix and a suffix in $\cL$.
Apply \Cref{prop:positive} to the resulting term at the end of
transition $j$. Subtracting the prefix, suffix and constant contributions
changes the exponent by an element of $V$, proving the first assertion.
For the last arc alone go to its tail by large arcs and follow it by
a suffix in $\cL$. The prefix along large arcs has bounded integral
exponent, since main paths and merged doublings contribute zero and
the remaining level differences sum to at most $2^{340}K$. Its exponent
is therefore a multiple of $\one$. The same argument proves the claim.
\end{proof}

\begin{lemma}\label{lem:central}
In a term of \eqref{eq:column} every excursion has latest restoration
in transition $i$, and its distance satisfies
\begin{equation}\label{eq:distance}
         \prhigh(\Delta)\in\Q_{>0} e_i,\qquad
         B_i/\Phi_7\le\Delta\le\Phi_7 B_i .
\end{equation}
One excursion skips both terminal segments $i_0$ and $i$. All the
other excursions traverse no part of these segments and skip neither
of them nor any low terminal segment.
\end{lemma}
\begin{proof}
The high projection of $d_\pi$ is a positive multiple of $e_i$
by \Cref{lem:column,prop:positive}. It is the sum of the projections
of the excursion distances and the selected ordinary widths of high
transitions. The latter are nonnegative with a positive coordinate
at their own transition, by \Cref{prop:positive} applied immediately
before the ordinary restoration. The excursion projections have
the same property at their latest restoration by \Cref{lem:projection}.
This proves \eqref{eq:distance} by the scale bounds. It also excludes
small choices of ordinary segments of earlier high transitions.

All paths of $\cL$ traverse every terminal segment. Thus a skipped
segment is crossed by a unique excursion. Inserting an excursion that
skips a low segment by itself into $\cL$ shows by \Cref{lem:prefix}
that it skips $i_0$. Insert the excursion skipping $i$ by itself,
using main paths for ordinary segments of high transitions. Its high
projection still has just the $i$th coordinate and its restoration is
available at this truncation. By \Cref{lem:column} the resulting term
still occurs in \eqref{eq:column}, hence skips $i_0$. This proves
the assertion.
\end{proof}

Call the excursion across $i_0$ the \emph{central excursion}.
Its endpoints will supply the two labels. We first show that
the other excursions require very little additional information.

\subsection{The two endpoints}

Mark an interior point in each terminal segment, and denote the mark
of $i_0$ by $o_*$. Use levels to measure distances. For a retained
pair $(p,i)$, consider all its terms of \eqref{eq:column} at the end
of the column and at any truncation where it occurs. The least index
skipped by its central excursion is $p+1<i_0$. Call the endpoint on
the side of $o_*$ containing the mark of $p+1$ the endpoint $a$, and
the opposite endpoint $b$. The smallest index of a mark between $a$ and $o_*$ is
$p+1$, so $a$ determines $p$. Endpoints
cannot be internal to a contracted segment.

An endpoint at distance at least $B_i/\Phi_9$ from $o_*$ determines
$i$, since by \eqref{eq:distance} the possible ranges
$[B_i/\Phi_9,\Phi_7B_i]$ are disjoint. At least one endpoint has this
property. Discard any pair for which $a$ ever does. By
\eqref{eq:endpoints} this loses fewer than $2^{342}K$ pairs. Now $b$
determines $i$. For fixed $b$ the high projections of the distances
are equal. Indeed they can differ only in coordinate $i$, and the
difference in actual values is less than $3B_i/\Phi_9$, too small
for a nonzero coordinate. The difference lies in $V$, so the levels
of the possible $a$'s differ by less than $B_{i_0}/\Phi_{12}$ by
\eqref{eq:tiny}. In particular all these excursions skip exactly
the same high terminal segments, each of width at least $B_{i_0}/2$.

For a step $e\in\cD$ let $\mu_e$ indicate the terminal segments
crossed completely by its small arc. Consider
\begin{equation}\label{eq:Psi}
 \Psi:\Q^{\cD}\longrightarrow\Q^r\oplus\Q^{r-i_0+1},
       \qquad \mathbf e_e\longmapsto(\mu_e,\prhigh(l_e)).
\end{equation}
For an excursion sum these vectors over its chosen small arcs from
$\cD$. The first part records precisely the segments skipped, by
\Cref{prop:rank}. The second part is $\prhigh(\Delta)$ if the last
arc belongs to a step of $\cD$, and $\prhigh(\Delta-l)$ otherwise,
where $l$ is the last span. Indeed every preceding exceptional small
arc ends outside $\cL$ and is counted. Both parts vanish above $i$
for excursions of \eqref{eq:column}, by \Cref{lem:projection,lem:central}
and the span bounds.

If $b$ is the final endpoint, it determines the last arc. If $a$ is
final and its step lies outside $\cP$, first discard the rows arising
from such steps set aside in \Cref{lem:disjoint}. There are fewer
than $2^{22}q^3$ of these rows. The remaining possible last arcs
outside $\cP$ have disjoint interval interiors and span at least
$B_{i_0}/3$. For fixed $b$ at most one such $a$ is possible by the
distance bound above. Discard these pairs too, losing fewer than
$2^{342}K$ further pairs. All exclusions apply simultaneously to
every truncation, since the count uses only the vertex determining
the row or column.

We have proved that for each retained central excursion its vector
in \eqref{eq:Psi} is
\begin{equation}\label{eq:PQ}
             \mathbf P_p+\mathbf Q_b .
\end{equation}
Here $\mathbf P_p$ is the indicator of the low suffix
$p+1,\ldots,i_0-1$ in the first part. The vector $\mathbf Q_b$
has only high coordinates, with a one in the terminal segment
coordinate $i$ and zeros above $i$ in both parts. This decomposition
is the link between the rank of the incidence matrix and the number
of other excursions.

\section{The rank of the excursion vectors}\label{sec:rank}

\begin{proposition}\label{prop:rank2}
The central excursions retained in \eqref{eq:PQ} span a space of
dimension at least $2m-q^{3.9}$. Fewer than $q^{3.91}$ columns with
$h_{0i}=0$ have a noncentral excursion in \eqref{eq:column} whose
second part in \eqref{eq:Psi} has a nonzero $i$th coordinate, at
any truncation of the column.
\end{proposition}

\begin{proof}
Choose for each retained pair one central excursion at the end of
its column. Temporarily restrict to endpoints $b$ used by at least
$q^{11/4}$ such pairs. This costs at most $Zq^{4+11/4}$ pairs by
\eqref{eq:endpoints}. Together with \Cref{prop:classes} and the
endpoint exclusions, fewer than $q^{6.81}$ original incidences
are now absent. Since a column has at most $2q^3$ entries, it has
fewer than $q^{0.3}$ such endpoints.

Independently choose one of the remaining endpoints uniformly in
each nonempty column and take the pairs using it. We claim that one
can give degree at least $q^2$ to all but $q^{3.85}$ of the $2m$
original point and line copies. Before the random choices, fewer
than $4q^{3.81}$ copies have degree below $q^3/2$, by counting lost
incidences. A copy occurring as a column receives at least $q^{11/4}$
edges automatically. At any other copy with degree at least $q^3/2$,
the incident pairs are in distinct columns, since each column
represents one copy and no original incidence is used twice.
Its selected degree $t$ therefore satisfies
\[
 \Pr(t<q^2)\le2^{q^2}\mathbb E(2^{-t})
 \le 2^{q^2}(1-1/(2q^{0.3}))^{q^3/2}
 \le 2^{q^2}\exp(-q^{2.7}/4).
\]
The sum over $2m$ copies is less than one, proving the claim.

The graph on the original copies now has fewer than $q^{3.9}$
components, counting isolated vertices. Indeed each component
containing a vertex of degree at least $q^2$ has at least $q^2$
vertices. The selected vectors $\bar\alpha_a+\bar\beta_b$ thus
have rank at least $2m-q^{3.9}$, by changing signs on one side
and taking a spanning tree in each component.

For these choices write $\mathbf Q_i$ for the single vector
$\mathbf Q_b$ used in column $i$. The distinct $\mathbf P_p$ are
independent as indicators of nested nonempty suffixes. The
$\mathbf Q_i$ are independent of these and one another by their
last nonzero terminal coordinates. Hence there is a linear map
sending $\mathbf P_p$ to $\bar u_p$ and $\mathbf Q_i$ to $\bar v_i$.
By \eqref{eq:class} it sends the selected excursion vectors to the
incidence sums just counted. This proves the rank assertion.

For every column as in the second assertion take one offending
vector. By \Cref{lem:central} its first part vanishes at $i$ and
both parts vanish above $i$. These vectors are independent modulo
the span of all the selected $\mathbf P_p,\mathbf Q_i$. Descending
in $i$, the terminal coordinate first eliminates $\mathbf Q_i$
if present, then the second coordinate eliminates the offending
vector. Since both the selected sums and all these extra vectors
lie in the image of $\Psi$, \eqref{eq:dimension} bounds the number
of such columns by $q^{3.9}+2^{30}q^3<q^{3.91}$.
\end{proof}

\begin{corollary}\label{cor:unique}
After further deletions costing in total, including all permanent
deletions so far, fewer than $q^{6.93}$ original pairs, each
noncentral excursion in a remaining column is determined by its
last arc. That arc is one of the $d_i'$ exceptional small arcs of
the column. This holds simultaneously at every truncation.
\end{corollary}
\begin{proof}
Return to all pairs retained in \eqref{eq:PQ}, undoing the temporary
choices in the proof of \Cref{prop:rank2}. Delete the columns in its
second assertion, losing at most $2q^{6.91}$ pairs.

For a noncentral excursion its distance $\Delta$ has positive $i$th
coordinate by \Cref{lem:central}, but the second part of its vector
has zero there. Its last arc must therefore be outside $\cD$, with
span $l$ having the same $i$th coordinate as $\Delta$. By
\Cref{lem:projection} this arc belongs to transition $i$. The high
coordinates of $\Delta-l$ are all nonpositive. A negative one would
make the actual distance before the last arc negative, by the highest
nonzero coordinate rule. Thus \eqref{eq:tiny} gives
\begin{equation}\label{eq:before}
              0\le\Delta-l<B_{i_0}/\Phi_{12}.
\end{equation}
No low terminal segment or segment $i_0$ is skipped by
\Cref{lem:central}. The part before the last arc is too short to
skip any higher terminal segment, and the last arc cannot skip one
since it is outside $\cP$. Inserting the excursion alone into $\cL$
now shows it uses no small arc of $\cP$.

Remove columns whose possible last arcs were excluded by
\Cref{lem:disjoint}, at most $2^{20}q^3$ columns. The remaining
last arcs have length at least $B_{i_0}/3$ and disjoint interval
interiors. If the excursion before this last arc meets a step outside
$\cL$ of $\gF\setminus\cP$, $\gB$ or $\gG$, delete the column as
well. By \Cref{lem:dimension,lem:recount} there are fewer than
$2^{29}q^3$ such steps. Each affects at most one possible last arc,
since by \eqref{eq:before} it lies within $B_{i_0}/\Phi_{12}$ levels
of its small parent, and these parents are separated by at least
$B_{i_0}/3$ levels. Each column costs at most $2q^3$ pairs, giving
the claimed total.

Every interior vertex left is a step of $\cP$ using its large arc.
Starting at the tail of the last arc and going back by these unique
arcs to the first vertex in $\cL$ determines the excursion.
\end{proof}

\section{Proof of the main theorem}\label{sec:end}

We construct the functions of \eqref{eq:add} from the extreme possible
positions of a lattice step. Two features of \eqref{eq:arc} matter.
Its translations occur only in coordinates above the row index, and
in coordinate $s$ they range over precisely $k_s$ consecutive values.

\subsection{Labels and extreme positions}

Discard columns with $d_i'>\lambda/1000$. By \eqref{eq:groups}
this costs at most $2\cdot10^3\,2^{300}Kq^3/\lambda$ pairs.
The marks in the low terminal segments and segment $i_0$ divide the
chain into intervals. Discard a pair if its endpoint $a$ can be in
the same interval as an endpoint of a noncentral excursion of that
column. In any such interval the rule for finding $p$ from $a$ gives
just one row, since the marks between $a$ and $o_*$ are fixed. By
\Cref{cor:unique} this costs at most $2\sum_i d_i'$ pairs.

At least $q^7/2$ pairs remain by \eqref{eq:size}. In each column take
the largest remaining group of rows becoming active together, as
in \Cref{sec:flow}, and use its truncation. Write $E_0$ for the pairs
so obtained. By \eqref{eq:groups},
\begin{equation}\label{eq:many}
                     |E_0|\ge q^7/(2\lambda).
\end{equation}
In the lattice graph of each column we keep \emph{all} the arcs
at this truncation, including those of rows outside $E_0$.

For $(p,i)\in E_0$ take all terms of \eqref{eq:column} of row $p$.
Give each term the row label $a$ and the column label
\[
              \gamma=(i,b,\text{side of }b,\sigma),
\]
where $\sigma$ is the set of last arcs of its noncentral excursions.
This set determines those excursions and their chain order by
\Cref{cor:unique}. Include the side of $a$ in its label if needed.
The number of row labels is at most $Zq^4$, and that of column labels
at most $Zq^4 2^{\lambda/1000}=Zq^{4.001}$ by \eqref{eq:endpoints}.
Together these are fewer than $q^{4.01}$.

Fix a label pair $(a,\gamma)$. For each coordinate $s$ in the chosen
group or inactive at its truncation, write $m_s,M_s$ for the minimum
and maximum of $f_{\pi,s}$ over terms with these labels.

\begin{lemma}\label{lem:extreme}
We have $M_s-m_s\le k_s-1$. Moreover there exist functions of the
individual labels with values in $\Q^2$ such that
\begin{equation}\label{eq:extremes}
 \bigl(m_s,\ M_s-(k_s-1)\ind_{s<p}\bigr)=R_s(a)+C_s(\gamma).
\end{equation}
The row function is the same for all columns.
\end{lemma}
\begin{proof}
Fix the excursions for the moment. The central excursion has fixed
endpoints. Its contribution in coordinate $s$ is the coordinate of
the difference of their levels, independently of its interior, since
the other contributions to this difference are constants. The other
excursions are fixed by $\sigma$. The choices of ordinary segments
in high transitions contribute zero at $s$, by \Cref{lem:central}
and the choice of the first block where the group occurs. Thus all
variation comes from the parts in $\cL$ before, between and after
the excursions.

These parts can be chosen independently between their respective
ends. Indeed any such part extends to a full path of $\cL$, by
joining a prefix and suffix at its ends. It traverses exactly the
terminal segments between those ends. Replacing it preserves the
high projection by the definition of $V$, and the central excursion
still skips $i$ and uses a restored arc of this transition. By
\Cref{lem:column} the term therefore remains in the same sum.

In fact we can replace each excursion from $x$ to $y$ by a fixed
path in $\cL$ between those vertices. To see this, use main paths
inside ordinary segments. The total number of level boundaries
crossed by the available exceptional small arcs and the arcs of
$\gB$, counting each arc once, is less than $\Phi_2 A_{i_0}$ by
\eqref{eq:scales} and the bounds on their numbers. By
\eqref{eq:distance} there is a boundary strictly between $x$ and $y$
crossed by none of them. All paths of $\cL$ then meet the same
$\gG$ step at this boundary, or traverse the same contracted segment
if the boundary is internal to one. Join there a path through $x$
and a path through $y$. In the contracted case one may use the
common ends of the segment, since neither endpoint of the excursion
is internal to it.

Making these replacements completes every combination of variable
parts to a path of $\cL$. By \Cref{lem:box} its $s$th coordinate
lies in $[0,k_s-1]$. Returning to the original excursions changes it
by a fixed amount even when the interior of the central excursion
varies. This proves the width bound.

For additivity let $d_s^-(x,y)$ and $d_s^+(x,y)$ be the extreme
$s$th coordinates of exponents of paths in $\cL$ from $x$ to $y$,
and let $o,t$ be the source and sink. If $a$ is on the left of $o_*$,
assign to $a$ the two values
\[
                -\lev(a)_s+d_s^\pm(o,a),
\]
where the subscript on a level denotes its coordinate in $\Vone$.
When $a$ is on the right assign $\lev(a)_s+d_s^\pm(a,t)$.
We show that the remainder of each extremum depends only on $\gamma$.

Consider the left case. If a noncentral excursion precedes the central
one, let $y$ be the end of the last such excursion. It depends only
on $\gamma$, since each noncentral excursion stays on one side of
$o_*$. The first mark towards $o_*$ from $y$ lies before $a$ by the
interval deletion. The entrance $w$ to its terminal segment is
obligatory between $y$ and $a$ and depends only on $\gamma$. Thus
\[
 d_s^\pm(y,a)-d_s^\pm(o,a)
              =d_s^\pm(y,w)-d_s^\pm(o,w).
\]
If there is no preceding excursion the difference is zero. All
other parts have ends determined by $\gamma$, including the
contribution of $b$. Since extrema over independent parts add, this
proves the assertion on the left. On the right split at the exit
of the first marked segment encountered going back from the next
excursion. This gives the same conclusion for the suffix. Finally
$p$ is determined by $a$, so the correction in \eqref{eq:extremes}
belongs to the row function.
\end{proof}

\subsection{Choosing a path in each column}

\begin{lemma}\label{lem:residues}
In each column there is a path of \Cref{cor:flow} with zero residues
in the active coordinates such that, for every label pair of $E_0$
used on the path, the vector in \eqref{eq:extremes} vanishes at all
but at most $100\lambda$ inactive coordinates.
\end{lemma}
\begin{proof}
Every arc extends to a path between the two boxes. At an inactive
coordinate $s$ such a path is constant with value in $[0,k_s-1]$.
For $s<p$ this gives $0\le m_s\le M_s\le k_s-1$. For $s>p$ every
translation by $0,\ldots,k_s-1$ occurs in \eqref{eq:arc}, which
forces $m_s=M_s=0$.

Choose the inactive residues independently and uniformly from
$0,k_s-1$, counting coincident options twice. If the vector in
\eqref{eq:extremes} is nonzero at an inactive $s$, then $s<p$
and either $m_s>0$ or $M_s<k_s-1$. At least one choice of residue
precludes the label pair entirely. Thus for a pair with more than
$100\lambda$ such coordinates the probability of even one usable
arc is at most $2^{-100\lambda}$. There are fewer than $q^9$ label
pairs. Since $q^9 2^{-100\lambda}<1$, some residue class excludes
all the offending pairs. Take its path from \Cref{cor:flow}.
\end{proof}

\mainThm*
\begin{proof}
The first inequality is \Cref{prop:upper}. Under assumption
\eqref{eq:short}, use \Cref{lem:residues} in each remaining column.
For every $(p,i)\in E_0$ select one arc of row $p$ on this path,
which exists by \Cref{cor:flow}. List the selected rows in order
along the path, attaching to each entry the labels of its term.

Use the functions in \Cref{lem:extreme} to define $F_s$ by
\eqref{eq:add}, extending individual functions arbitrarily where
they were not needed. If a point of the class does not lie on the
line of the column, its row is inactive by \eqref{eq:incident}.
Thus \Cref{lem:residues} gives condition~\ref{it:zero} of
\Cref{prop:order}.

Take entries $p>p'$ of one list and an intervening row $s<p$.
All three rows first occur in the same group. We show that the
$s$th positions of the two arcs would agree if their values of
$F_s$ agreed. Write $m,M$ and $m',M'$ for their extrema at $s$,
and $k=k_s$. Equality in \eqref{eq:extremes} would give
\[
             m=m',\qquad M-(k-1)=M'-(k-1)\ind_{s<p'}.
\]
At row $p$ there is no translation in coordinate $s$ in
\eqref{eq:arc}. The starting position is a multiple of $k$ in
$[m,M]$, hence is $k\lceil m/k\rceil$ by the width bound. If $s<p'$,
the other position is the same by $m'=m$. If $p'<s$, we have
$M'=M-(k-1)\le m=m'$. The untranslated coordinate at the other
arc is therefore exactly $m$. Adding one of $0,\ldots,k-1$ to
obtain a multiple of $k$ gives again $k\lceil m/k\rceil$.

But the intervening arc of row $s$ strictly increases this coordinate,
and no arc decreases it. Thus the two values of $F_s$ differ,
establishing condition~\ref{it:sep}. By \Cref{prop:order} the lists
have fewer than $q^{6.7}$ entries in total, contradicting
\eqref{eq:many} since $q^7/(2\lambda)>q^{6.7}$. The chain in
\eqref{eq:short} cannot exist. Hence
\[
   \ell(2^n-1)>n-1+c+K\ge n-1+\ell(n). \qedhere
\]
\end{proof}

\subsection*{AI Declaration}
The construction and proof were discovered by OpenAI's GPT-6.3 Astra under the substantial direction of the author. The manuscript and the Lean formalization were written by Anthropic's Claude Opus~5.5. The author takes full responsibility for the content.

\end{document}